\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On a general Gaussian Weil eightfold the minus theta image lies on no quadric of rank below 24, and dominant finite-cover sources need coefficients of dimension at least 78},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; written up by Claude Opus 5.5 (Anthropic) at effort max}}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,xurl,microtype}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}

\newcommand{\C}{\mathbf C}

\newcommand{\Nm}{\operatorname{Nm}}

\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/algebraic-cycles-and-motives-workbench/tree/main/work/WB-0244/v1}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches/blob/main/works/WB-0244.md}
\title{On a general Gaussian Weil eightfold the minus theta image lies on no quadric of rank below 24, and dominant finite-cover sources need coefficients of dimension at least 78}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode {\small(arguments, first text)}\\ Claude Opus~5.5 (Anthropic) at effort max {\small(write-up)}}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}
\begin{document}\maketitle\begin{abstract}Let $A$ be a general even principally polarized abelian eightfold with an action of $\mathbf Z[i]$ of signature $(4,4)$. We prove that the quadratic ideal of its minus theta map has dimension $35$ and that its least nonzero rank is $24$; so no smooth quadric eightfold, which van Geemen's construction of Weil cycles on Gaussian fourfolds uses, arises from these sections. For a family of Galois covers of curves whose multiplicity space in first cohomology has dimension eight and Hodge numbers $(4,4)$, with a coefficient character field containing $\mathbf Q(i)$, a period image of dimension sixteen forces every complex inducing block to have dimension at least $78$, an imprimitive coefficient at least $156$, and a coefficient with an ordered tensor decomposition at least $100$; a reflection in the coefficient image bounds the period image by fifteen. For a perfect complex on an abelian $2n$-fold of Weil type whose twisted Chern character is a nonzero Weil class, strong semiregularity for a coherent finite group of translations and tensor twists, as in the deformation method of Markman and Perry, holds exactly when the invariant second self-Ext has dimension $2n(2n-1)$. We exhibit a sixteen-line character whose two-level extensions have invariant dimension $448$, show that complexes supported on translates of proper abelian subvarieties never attain the equality, and identify the semiregularity trace kernel of the Abel ideal of a genus-four curve with the dual of its space of canonical quadrics.\end{abstract}

\section{Three constructions for eightfold Weil classes}
Let $(A,\theta)$ be a polarized complex abelian variety of dimension $2n$ with an action of an imaginary quadratic field $K$. Assume the Rosati involution induces conjugation on $K$ and its two eigenvalues occur with equal multiplicity $n$ on $H^{1,0}$. The determinant $W_K=\bigwedge^{2n}_K H^1(A,\Q)$ is then a two-dimensional space of rational Hodge classes in $H^{2n}(A,\Q)$. A cycle detecting this space has nonzero projection onto the two conjugate determinant lines. Our question is whether constructions that detect these lines in dimensions four and six reach the sixteen-dimensional period domain in dimension eight.

Van Geemen's fourfold construction pulls a ruling back from a smooth quadric \cite[Proposition~3.6 and Theorem~3.7]{vG96}. On a general principally polarized Gaussian eightfold with even Gaussian Hermitian lattice, a theta structure identifies the minus eigenspace of sections of $2\theta$ with $\bigwedge^2\C^{16}$. We prove that its complete space of quadratic relations has dimension $35$ and least nonzero rank $24$ (Corollary~\ref{cor-all-eightfold-quadrics}). A smooth quadric eightfold would require rank ten.

For families of finite covers take a nontrivial irreducible complex representation of the deck group whose character field contains $\Q(i)$. If its multiplicity space in first cohomology has dimension eight and Hodge numbers $(4,4)$, a reflection anywhere in the faithful coefficient image forces the period image to have dimension at most fifteen (Theorem~\ref{thm-gaussian-reflections}). Theorem~\ref{thm-gaussian-cover-rank} and Corollary~\ref{cor-gaussian-cover-rank} give a uniform rank restriction even in the absence of reflections: every inducing block has dimension at least $78$, an imprimitive coefficient has dimension at least $156$, and an ordered tensor coefficient has dimension at least $100$. These are necessary conditions; the existence of a dominant source at any boundary degree is open. The Eisenstein family of Severn uses a different character field \cite[\S9]{Severn}.

On the split Gaussian elliptic product, gabrielov\_cell constructed positive sums of graph and coordinate subtori carrying a Weil component. A rational Chebyshev polynomial in scalar endomorphisms also projects any middle class to the two determinant lines \cite[Theorems~1--3]{GabrielovCalibration}. Those results prescribe cohomological projections on an individual fibre. The obstruction below concerns deformation of an actual equivariant object on the whole family.

For the deformation of sheaves used by Markman \cite[Theorem~1.2]{MarkmanICM} and Perry \cite[Theorem~1.2]{Perry}, fix a rational $(1,1)$ class $B$ and a perfect complex $E$ with $e^B\operatorname{ch}(E)$ a nonzero pure Weil class. For a coherent action of a finite group of translations and degree-zero tensor twists, and a linearization of $E$, the ordinary degree-two semiregularity map is injective on the invariants precisely when $\dim\operatorname{Ext}^2(E,E)^G=2n(2n-1)$. Theorem~\ref{thm-pure-weil-ext} gives the pointwise criterion. We exhibit a sixteen-line character for which the two-level extensions have invariant dimension $448$, including simple examples. Bhattacharjee and Bhattacharya first used a localized obstruction on sixfold graph threefolds \cite[subsection on the support of an object meeting the criterion]{BBDense}. An obstruction for complexes supported on abelian translates of arbitrary dimension and an exact trace kernel for the Abel ideal of a genus-four curve give two other tests.

For Abel ideals, Markman's genus-four observation \cite[\S6, exercise~2]{Java} leaves the size of the obstruction-trace kernel to be determined. Theorem~\ref{thm-abel-ideal-trace} identifies it with the dual space of canonical quadrics.

Several recent preprints study the same eightfolds or the same methods from other sides. Yates proves that if an algebraic cycle on the product of a very general abelian eightfold of Weil type for $\mathbf Q(i)$ with split Hermitian form and an abelian variety defined over a field over which its moduli point is not algebraic has a nonzero component along the Weil classes, then the Weil classes of every member of the family are algebraic; he also shows that constructions built from Hodge classes on varieties of dimension at most three never reach the Weil classes of such an eightfold with Hodge group $\mathrm{SU}(4,4)$ \cite{Yates}. Newton studies secant Chern characters and Hochschild evaluation on Weil-type eightfolds and obtains obstructions for several geometric constructions \cite{Newton}. For the semiregularity step, Fern\'andez Paniagua shows that on a principally polarized abelian fourfold $X$ no simple coherent sheaf whose Chern character lies in the plane spanned by the real and imaginary parts of $\exp(\sqrt{-d}\,\Theta)$, $d\ge2$, is semiregular, and carries this to the secant objects on $X\times\widehat X$ that give the Weil classes of the associated eightfold \cite{FernandezPaniagua}; he also contrasts derived deformation obstructions for split Weil sixfolds and eightfolds \cite{FernandezPaniaguaBC}. Saller, with Claude, shows that Markman's method does not transfer to quartic CM fields in two cases \cite{Saller}. Tanaka answers in the negative Markman's question whether the semiregularity theorem of Buchweitz and Flenner holds under a weaker injectivity hypothesis, with a simple vector bundle of rank four on principally polarized abelian varieties of every dimension at least three \cite{Tanaka}. For finite covers, Severn proves the algebraicity of the Weil classes on every abelian eightfold of Weil type for $\mathbf Q(\sqrt{-3})$ of signature $(4,4)$ with split discriminant, from covers of the line with monodromy group the Shephard--Todd group $G_{34}$ and reflections as local monodromies \cite{Severn}, and, for the Gaussian field, on every abelian sixfold of Weil type of discriminant $[-3]$, from covers with monodromy group $W(E_8)\cdot\mu_4$ \cite{SevernGaussian}; his transfer theorem derives the algebraicity of Weil classes from a lattice condition, the dominance of the period map of a family of Prym--Tyurin factors and a condition on the Hermitian discriminant \cite{SevernTransfer}. Section~\ref{sec-finite-cover-eightfolds} gives necessary conditions for that dominance for Gaussian eightfolds; by Theorem~\ref{thm-gaussian-reflections}, reflections in the coefficient image, which suffice for Severn's Eisenstein eightfolds, cannot give it. These works are cited for their own statements; the results below are proved here independently of them.

\section{Proof overview}
The involution on theta coordinates is matrix transposition. A relation descending through its minus projection must vanish on symmetric matrices. This forces an alternating four-form supported on affine two-planes in a four-dimensional binary vector space. Fourier transformation on the eight pairs of each fixed displacement turns rank into the number of nonzero character values. The incidence constraints between displacements give the sharp lower bound.

For cover sources we pass to a stabilizer of a reflection component. This preserves the multiplicity variation, while the Euler formula bounds the number of parameters of the pointed base. The classification of high-rank reflection groups leaves scalar twists of root representations and one rank-six group with Eisenstein character field.

For complexes, the two Weil generators become volume elements on complementary spaces. Their common quadratic annihilator is the space of mixed products. Hochschild evaluation and Serre duality turn this into a numerical injectivity test. In the support calculation, the trace of multiplication by a normal coordinate measures the first-order motion of a component, with coefficient its alternating generic length.
\section{The quadratic relations of a general Gaussian eightfold}
\label{sec-theta-eightfolds}
This section tests the most direct extension of van Geemen's fourfold construction and identifies exactly where that extension stops.

For an even principal Gaussian abelian variety of dimension $2n$,
with the theta structure used in \cite{vG96}, van Geemen's
Corollary~2.4 gives
\[
 \dim H^0(A,2\Theta)_-=2^{n-1}(2^n-1).
\]
Here the subscript denotes the minus eigenspace of the induced
involution on second-order theta sections.
His Lemma~3.3 identifies the base locus of the minus projection on an indecomposable member as $2^{2n}$ two-torsion points \cite[pp.~621--622]{vG96}. For $n=2$, Proposition~3.6 produces a smooth quadric fourfold in the resulting $\mathbf P^5$; Theorem~3.7 then proves that the pullback of a ruling plane detects the Weil classes. For $n=4$, the same general statements give $120$ sections, a map to $\mathbf P^{119}$, and $256$ base points. They do not give a quadric eightfold in $\mathbf P^9$.

We examine the precise space of quadratic relations obtained by applying the same symmetry to the theta identities. Put $G=\mathbf F_2^4$ and let $V$ have basis $(e_u)_{u\in G}$. The second-order theta coordinates form a matrix $(X_{uv})_{u,v\in G}$. The involution transposes this matrix, so its minus eigenspace identifies with $\bigwedge^2V$. The vanishing theta constants in \cite[Lemma~2.3 and \S3.5]{vG96} give the $120$ quadratic forms
\begin{equation}\label{eq-theta-forced}
 Q_{a,b}(X)=\sum_{u,v\in G}(-1)^{(u+v)\cdot b}
 X_{uv}X_{u+a,v+a},\qquad a\cdot b=1.
\end{equation}
A linear combination descends through the minus projection when it vanishes on the plus space of symmetric matrices. There are no mixed terms, since each form is invariant under transposition.

\begin{theorem}\label{thm-theta-rank}
The combinations of \eqref{eq-theta-forced} that descend to the minus eigenspace form a vector space of dimension $35$. Every nonzero form in this space has rank at least $24$, and rank $24$ occurs. In particular this space contains no rank-$10$ quadric.
\end{theorem}

We first prove this linear-algebra assertion. We then show that these
are all the quadratic relations of the minus projection on a nonempty
Zariski-open subset of the even principal Gaussian family.

\begin{proof}
For $a\cdot b=1$ define the skew matrix
\[
 (P_{a,b})_{u,w}=(-1)^{u\cdot b}\,\mathbf1_{w=u+a}.
\]
For fixed nonzero $a$, the eight permitted characters form a basis of the skew matrices supported on displacement $a$. Different displacements have disjoint support. Consequently these $120$ matrices form a basis of $\bigwedge^2V^*$.

Associate to $Q=\sum c_{a,b}Q_{a,b}$ the symmetric tensor
$T=\sum c_{a,b}P_{a,b}\otimes P_{a,b}$ on $\bigwedge^2V$. Substitution gives
\[
 Q(vv^{\mathsf t}+ww^{\mathsf t})=2T(v\wedge w,v\wedge w).
\]
Since every complex symmetric matrix is a sum of rank-one symmetric matrices, $Q$ vanishes on the symmetric matrices if and only if $T(v\wedge w,v\wedge w)=0$ for every $v,w$. Polarizing first in $w$ and then in $v$ gives
\[
 T(x\wedge y,x\wedge z)=0,\qquad
 T(x\wedge y,w\wedge z)=-T(w\wedge y,x\wedge z).
\]
Together with the two wedge antisymmetries, these identities say that $T$ is induced by an alternating four-form $\xi\in\bigwedge^4V^*$:
\[
 T_\xi(x\wedge y,z\wedge w)=\xi(x,y,z,w).
\]
Exchanging the middle two indices shows that the restriction of $Q$ to the skew matrices is a nonzero scalar multiple of this form. Thus their ranks agree.

Let $\tau_s e_u=e_{u+s}$ and $\epsilon_t e_u=(-1)^{t\cdot u}e_u$. On the skew matrices $P_{a,b}$ these operations have characters $(-1)^{b\cdot s}$ and $(-1)^{a\cdot t}$. The pairs of characters are distinct. Hence their invariant symmetric tensors are exactly the diagonal tensors $\sum c_{a,b}P_{a,b}^2$. It follows that the descending forms identify with the four-forms invariant under every $\tau_s$ and $\epsilon_t$.

Sign invariance forces $\xi(e_u,e_v,e_w,e_z)=0$ unless $u+v+w+z=0$. For distinct indices this means that they form an affine two-plane. Translation identifies the coefficients on the four cosets of a fixed two-dimensional subspace $P\subset G$. Translation inside $P$ is a double transposition on its four vertices and preserves its wedge orientation. There is therefore one free coefficient $c_P$ for each such subspace. Their number is
\[
 \frac{(16-1)(16-2)}{(4-1)(4-2)}=35.
\]

It remains to prove the sharp rank bound. Call $P$ active when $c_P\ne0$, let $U$ be the union of the nonzero vectors in the active planes, and put $m=|U|$. For $a\in U$, let $k_a$ count the active planes through $a$. Then
\begin{equation}\label{eq-plane-incidence}
 1\le k_a\le\left\lfloor\frac{m-1}{2}\right\rfloor,
 \qquad \sum_{a\in U}k_a=3\#\{P:c_P\ne0\}.
\end{equation}
The first bound holds because the other two nonzero vectors in different planes through $a$ are disjoint pairs.

There is an orthogonal decomposition
\[
 \bigwedge^2V=\bigoplus_{a\ne0}E_a,
 \qquad E_a=\langle e_x\wedge e_{x+a}:x\in G\rangle,
 \quad \dim E_a=8.
\]
Indeed the sign characters distinguish these summands. Choose a complement $H$ to $\langle a\rangle$ in $G$. In the basis $f_x=e_x\wedge e_{x+a}$, $x\in H$, translation invariance gives the convolution matrix
\[
 T_\xi(f_x,f_y)=b_a(y-x),\qquad
 b_a(z)=\xi(e_0,e_a,e_z,e_{z+a}).
\]
Here $H\cong\mathbf F_2^3$, $b_a(0)=0$, and $b_a$ has precisely $k_a$ nonzero values. Its eight character vectors diagonalize the matrix. If $r_a$ is its rank, then $r_a$ is the size of the Fourier support of $b_a$, and the total rank is $\sum_{a\in U}r_a$.

We record the required elementary Fourier facts. If a nonzero function $b$ on $\mathbf F_2^3$ satisfies $b(0)=0$, write $k=|\operatorname{supp}b|$ and $r=|\operatorname{supp}\widehat b|$. Then
\[
\begin{array}{c|cccccc}
\text{condition}&k=1&k=2&k=3&\text{any }k&r=2&r=3\\
\hline
\text{conclusion}&r=8&r\ge4&r\ge6&r\ge2&k=4&k=6.
\end{array}
\]
For two terms, the Fourier values have the forms $c_1+c_2$ and $c_1-c_2$, each four times. For three terms, factor out one character. The remaining two character differences are independent, so the four values are $c_1\pm c_2\pm c_3$, each twice. At most one vanishes, since two vanishing values would force a coefficient to be zero. A Fourier support of size one contradicts $b(0)=0$. A Fourier support of size two gives $b=c(\chi_1-\chi_2)$, supported on four points. For a Fourier support of size three apply the three-term argument to Fourier inversion: the value at zero vanishes, so exactly one of the four patterns vanishes, giving support size six. In particular a block with $k\le5$ has rank at least four unless $k=4$, when rank two is possible.

We now bound the sum of the ranks by considering $m$. If $m=3$, one plane is active and its three blocks have rank eight, giving $24$. The value $m=4$ is impossible. If $m=5$, exactly two planes are active and meet in one nonzero vector. No third plane can be contained in their union: a vector space cannot be covered by two proper subspaces. Four blocks have $k=1$, and the remaining block has $k=2$, giving rank at least $36$.

If $6\le m\le8$, every $k_a\le3$, so every active block has rank at least four and the total is at least $24$. If $m=9$ and $k_a=4$, the four planes through $a$ pair the other eight elements of $U$ under translation by $a$. Thus $U\cup\{0\}$, of size ten, is translation invariant under $a$. Its translation stabilizer has order a power of two dividing ten, and therefore has order at most two. At most one $a$ can have $k_a=4$. The rank is at least $8\cdot4+2=34$.

For $m=10$, the baseline rank is $20$. A total below $24$ would exclude $k=1$ and $k=3$ blocks, whose excesses above two are at least six and four. It would permit at most one $k=2$ block. All other $k$'s would be four, so $\sum k_a$ would be $40$ or $38$, contrary to divisibility by three in \eqref{eq-plane-incidence}. For $m=11$, $k_a\le5$, so rank three is impossible. A total below $24$ would make every block rank two and every $k_a=4$, giving the impossible sum $44$. Finally, if $m\ge12$, the rank is at least $2m\ge24$.

To attain $24$, take the invariant orbit sum for a single two-plane $P$. Its four terms are volume forms on the four disjoint coordinate four-spaces indexed by its affine cosets. Each volume form induces a nondegenerate pairing of rank six on the exterior square of its four-space. Mixed wedges are in the radical. The resulting rank is $4\cdot6=24$.
\end{proof}

\begin{lemma}\label{lem-generic-gaussian-theta-nulls}
Let $n\ge2$ and consider the even principal Gaussian period domain
\[
 \mathcal D_n=
 \left\{\tau=
 \begin{pmatrix}X&Y\\-Y&X\end{pmatrix}\in\mathfrak H_{2n}:
 X^{\mathsf t}=X,\ Y^{\mathsf t}=-Y\right\}.
\]
On a nonempty open subset, the only vanishing even theta constants
are those whose two genus-$n$ characteristics are equal and odd.
Their number is $2^{n-1}(2^n-1)$.
\end{lemma}

\begin{proof}
Write a characteristic as a pair $(m_1,m_2)$, where
$m_j=(a_j,b_j)\in\mathbf F_2^n\times\mathbf F_2^n$ and its parity is
$a_j\cdot b_j$. An even characteristic of genus $2n$ has the same
parity in the two factors. Changing summation variables
$(u,v)\mapsto(-v,u)$ in the theta series shows
\[
 \vartheta_{m_1,m_2}(\tau,0)
   =(-1)^{a_2\cdot b_2}\vartheta_{m_2,m_1}(\tau,0).
\]
Thus the equal odd pairs vanish identically, as in
\cite[Lemma~2.3]{vG96}.

At $Y=0$ the constant factors as
$\vartheta_{m_1}(X,0)\vartheta_{m_2}(X,0)$.
Every even theta constant is a nonzero holomorphic function on
$\mathfrak H_n$: symplectic change of marking reduces it to the
zero characteristic, nonzero at a product of elliptic periods.
The product of two nonzero holomorphic functions on this connected
domain is nonzero. Therefore a pair of even characteristics does
not vanish identically on $\mathcal D_n$.

Suppose $m_1,m_2$ are distinct odd characteristics, and put
$g_m(X)=\nabla_z\vartheta_m(X,0)$.
Differentiating the convergent theta series in a skew matrix
direction $B$ gives, at $Y=0$,
\[
 d_Y\vartheta_{m_1,m_2}(X,0)[B]
   =\frac{1}{2\pi i}\,g_{m_1}(X)^{\mathsf t}B\,g_{m_2}(X).
\]
It suffices to find one $X$ where these two gradients are not
proportional.

The integral symplectic group is transitive on ordered pairs of
distinct odd characteristics. Here is the finite-dimensional reason.
Characteristics are quadratic refinements of the symplectic form
on $\mathbf F_2^{2n}$, and parity is their Arf invariant.
Two odd refinements differ by pairing with a unique nonzero vector
$v$ isotropic for the first refinement. The orthogonal group of
that odd refinement is transitive on its nonzero isotropic vectors:
complete $v$ to a hyperbolic pair, and identify the orthogonal
complements using the standard normal form of a nonsingular
quadratic form over $\mathbf F_2$. The finite symplectic changes
lift to integral ones, since symplectic transvections generate
the group and lift integrally.

We may consequently reduce to two odd characteristics with their
only odd elliptic component in the first and second coordinates,
respectively. At a product of elliptic periods their gradients
are nonzero multiples of the first and second coordinate vectors.
Indeed the odd elliptic theta function has a simple zero at the
origin and each even elliptic theta constant is nonzero.
The theta transformation formula takes an odd gradient to a
nonzero scalar times one common invertible linear transformation
of that gradient; its other differentiated term is zero because
the odd theta constant is zero. Independence of the two gradients
therefore persists after undoing the change of marking.
The displayed derivative is nonzero for a suitable skew $B$.

Every even theta constant other than an equal odd pair is thus
nonzero somewhere on the connected domain $\mathcal D_n$.
There are only finitely many such constants, so the complement
of their zero loci is nonempty and open. The algebraic form of
the conclusion also follows below from the rank of the
multiplication map.
\end{proof}

\begin{corollary}\label{cor-all-eightfold-quadrics}
On a nonempty Zariski-open subset of each marked even principal
Gaussian eightfold component, the entire quadratic ideal of the
minus-projected image in $\mathbf P^{119}$ is the
$35$-dimensional space in Theorem~\ref{thm-theta-rank}.
Every nonzero quadric in that ideal has rank at least $24$.
In particular no ten sections of this minus eigenspace can map
the general fibre dominantly to a smooth quadric eightfold.
\end{corollary}

\begin{proof}
Let $g=8$ and let $X_\sigma$, $\sigma\in\mathbf F_2^g$, be the
second-order theta coordinates. The quadratic forms
\[
 Q_{a,b}=\sum_\sigma(-1)^{\sigma\cdot b}
                 X_\sigma X_{\sigma+a},
 \qquad a\cdot b=0,
\]
form a basis of all quadratic forms: for a fixed displacement $a$,
the permitted characters form the Fourier basis on the unordered
pairs $\{\sigma,\sigma+a\}$; when $a=0$ they form the basis on
the squares. The addition formula
\cite[\S3.5, pp.~622--623]{vG96} says
\[
 Q_{a,b}\bigl(\vartheta[\sigma;0](2\tau,2z)\bigr)
 =\vartheta[a;b](\tau,0)\,\vartheta[a;b](\tau,2z).
\]
The sections $\vartheta[a;b](\tau,2z)$, as $(a,b)$ ranges over the
even characteristics, form a basis of the even sections of $4\Theta$.
It follows that the full Kummer quadratic ideal is precisely the
span of the quadrics for vanishing even theta constants.

Lemma~\ref{lem-generic-gaussian-theta-nulls} makes this kernel,
on a nonempty open set, the span of the $120$ forms
\eqref{eq-theta-forced}. A quadric on the minus projection
pulls back to a polynomial involving only minus coordinates.
Its vanishing is equivalent to membership in the full kernel.
The intersection of that kernel with these polynomials is
exactly the $35$-dimensional space already computed.
Conversely every such polynomial vanishes on the projected image.

After a finite level cover the spaces of sections and their
multiplication are algebraic vector bundles and an algebraic
bundle map. The minimal kernel dimension is attained on a
Zariski-open set. Thus the nonempty analytic open just found
gives the asserted nonempty Zariski-open set.
Ten independent sections defining a map to a smooth $Q^8$
would pull its equation back to a nonzero rank-$10$ quadratic
form on the minus space, contradicting the rank bound.
\end{proof}

The smallest nonzero relation on this open set has a smooth
quotient quadric of dimension $22$. Its degree-eight cohomology
is below the middle and is generated by a hyperplane power.
Pulling back that class gives a multiple of $\theta^4$, whose
Weil projection is zero. Thus the direct ruling-class argument
cannot use any quadric of the general minus projection.
Special fibres may have additional relations. Cycles involving
singular loci, sections outside the minus space, and different
target varieties require other arguments.
\section{Restrictions on finite-cover eightfold constructions}
\label{sec-finite-cover-eightfolds}
This section bounds the period images available from low-rank finite coefficient systems on curves. It restricts a method for constructing detectors; it gives no lower bound for the degrees of arbitrary cycles.

The reflection classification rests on Cohen's published classification \cite[(2.4)--(2.7), pp.~386--390; (4.16), p.~412; (5.11)--(5.14), pp.~432--435]{CohenReflection}, with its correction \cite[p.~613]{CohenCorrection}, and Malle's character-field tables \cite[Tables~8.1--8.2, pp.~674--675; p.~676]{MalleFields}. A recent unrefereed treatment by lelong\_ridge and cm\_symmetry\_scout \cite[Theorems~A--B and \S\S2,5]{ReflectionSources} classifies the primitive reflection possibilities for eightfold images of dimension at least fifteen and proves a primitive reflection-free coefficient-rank bound of twenty-three for that threshold. That preprint is prior context; its proof is not an input to the classification step below. The two statements below use the sixteen-dimensional threshold for dominance. We give the induction and dimension arguments explicitly, including the case in which a complex block has no descent to the original character field.

\begin{theorem}[Gaussian character fields and reflections]
\label{thm-gaussian-reflections}
Let $V$ be a nontrivial irreducible complex representation of a
finite group, and suppose that its character field contains
$\Q(i)$.  Consider a family of connected finite Galois covers of smooth complex
curves with this finite group as labelled deck group. Suppose its $V$-multiplicity in first cohomology has dimension
eight and Hodge numbers $(4,4)$.  If the faithful coefficient
image contains a complex reflection, the corresponding period
image has complex dimension at most fifteen.
No realization of $V$ over $\Q(i)$ is assumed.
\end{theorem}

\begin{proof}
All coefficient groups below are replaced by their faithful
images, and points with identity coefficient inertia are filled
in.  For a nontrivial irreducible finite coefficient system $U$
of rank $r$ on a genus-$\gamma$ curve, write $b$ for its number
of genuine branch points and
$c_j=\operatorname{rank}(g_j-1)\geq1$ for their moving ranks.
The middle-extension Euler formula gives
\begin{equation}\label{eq-curve-euler}
 8=2r(\gamma-1)+\sum_{j=1}^{b}c_j.
\end{equation}
For fixed finite monodromy data, the covers have finite fibers
over the moduli of the pointed base.  Thus, for $r\geq2$,
\begin{equation}\label{eq-curve-dimension}
 \dim(\text{period image})
 \leq 3\gamma-3+b
 \leq 8+(3-2r)(\gamma-1).
\end{equation}
Positive genus gives at most eight; genus zero gives at most
$2r+5$.  For rank one the same calculation instead gives
\begin{equation}\label{eq-rank-one-curve-dimension}
 8=2\gamma-2+b,\qquad
 3\gamma-3+b=\gamma+7\leq12.
\end{equation}
This includes the unramified case.  Finite monodromy contributes
only discrete data over the pointed curve.  These middle-extension
conventions agree with
\cite[Proposition~1.1, Lemma~1.2, Remark~1.3 and
Theorem~2.5]{DettweilerWewers}.

We will use induction over $\C$, without a field-of-definition
assumption.  If $V=\operatorname{Ind}_H^G U$ and $C$ is the
covering curve, Frobenius reciprocity gives
\[
 \operatorname{Hom}_G(V,H^1(C,\C))
 \simeq\operatorname{Hom}_H(U,H^1(C,\C)).
\]
The latter is compact multiplicity cohomology on $C/H$.
It depends only on $C/\ker U\to C/H$.  Finite pushforward and
taking isotypic parts commute with middle extension: the stalks
are the same inertia-invariant spaces.  The isomorphism respects
the Hodge filtration and Gauss--Manin connection, since it is
induced by finite covering correspondences and deck transformations.
Consequently forgetting the other cover data does not increase
the period image.  Moreover, the induced-character formula gives
\begin{equation}\label{eq-induced-character-field-inclusion}
 \Q(\chi_V)\subseteq\Q(\chi_U).
\end{equation}
These statements do not assert that a complex block or its
polarization descends to the original character field.

Average a positive Hermitian form over the original coefficient
group.  Join two reflection root lines when they are not
orthogonal.  The connected components span mutually orthogonal
subspaces whose sum is nonzero and invariant, hence all of $V$.
The group permutes these subspaces transitively.  A block
stabilizer therefore induces $V$ from its irreducible action $U$
on one block.  The reflection subgroup on that block is
irreducible.  By \eqref{eq-induced-character-field-inclusion},
$\Q(\chi_U)$ still contains $\Q(i)$.
It suffices to bound the period variation for $U$.

Let $H$ now denote the faithful block group and let $R$ be the
subgroup generated by all reflections in $H$.  It contains the
irreducible reflection subgroup just constructed, so $R$ is
irreducible and normal in $H$.  Ranks at most five have period
dimension at most fifteen by the preceding estimates.  We may
therefore assume $r\geq6$, a genus-zero base, and a generating
product-one branch tuple in $H$.

The classification of finite irreducible reflection groups gives
the following possibilities in these ranks: the imprimitive
groups $G(m,p,r)$, the real groups $W(A_r)$,
$W(E_6),W(E_7),W(E_8)$, and $G_{34}$ of rank six.
Here the real types $B_r,D_r$ are in the imprimitive list.
For the nonreal primitive list see
\cite[(4.16), p.~412; (5.12), p.~435]{CohenReflection}.
Only the stated reflection classification is used; no
classification of arbitrary finite primitive linear groups is
being asserted.

If $R=G(m,p,r)$, it has a unique system of coordinate lines:
the exceptions in \cite[Lemma~(2.7), pp.~389--390]{CohenReflection}
all have rank at most four.  Every normalizer of $R$, hence $H$,
preserves this system.  Thus $U$ is induced from a finite
rank-one character of a line stabilizer.  Compact Shapiro and
\eqref{eq-rank-one-curve-dimension} bound its period image by
twelve.  No coordinate line is assumed to descend to $\Q(i)$.

Suppose next that $R=W(A_r)$ or one of the three real exceptional
groups.  In a rational root model, every complex normalizer
$h$ has the form $h=cA$ with $A\in\operatorname{GL}_r(\Q)$:
the rational intertwining equations for the automorphism of $R$
induced by $h$ have a one-dimensional solution space by Schur's
lemma.  The matrix $A$ is a rational similarity for the invariant
positive form and permutes root lines.  All roots have the same
length.  It sends one rational root to a rational multiple of
another, so its similarity factor is a rational square.
After rescaling, it is an orthogonal automorphism of the root
system.  A root-system automorphism is a Weyl element followed
by a Dynkin-diagram automorphism.  In types $A_r$ and $E_6$ the
extra diagram involution is $-w_0$; types $E_7,E_8$ have none.
It follows that
\[
 H\subseteq\C^*R.
\]
The scalar factors can be chosen to be roots of unity, since
both $h$ and the root-system automorphism have finite order.

In type $A_r$, the scalar-standard theorem
(Theorem~\ref{thm-scalar-standard-all-ranks}, proved independently
below) bounds the period image by fifteen in every rank and for
every finite scalar character.  Its proof does not use the
present reflection theorem or the coefficient-rank bound.

For $R=W(E_r)$, $r=6,7,8$, write the branch entries as
$g_j=\lambda_j w_j$ with $w_j\in R$ real orthogonal.
If every $\lambda_j$ were real, the generated group would have
real character field, contrary to $\Q(i)\subseteq\Q(\chi_U)$.
The product-one relation implies
$\prod_j\lambda_j\in\{1,-1\}$, since the scalar matrices
in the real root group are contained in $\{I,-I\}$.
Thus at least two of the $\lambda_j$ are nonreal.
For such an entry, the eigenspace of $w_j$ for
$\lambda_j^{-1}$ has dimension at most $\lfloor r/2\rfloor$,
because nonreal eigenvalues of a real matrix occur in conjugate
pairs with equal multiplicities.  Each of these two entries has
moving rank at least $\lceil r/2\rceil$, while every remaining
genuine entry has moving rank at least one.  Therefore
\[
 b\leq2r+10-2\lceil r/2\rceil.
\]
The corresponding bounds on $b-3$ are $13,13,15$.

Finally let $R=G_{34}$.  Its reflection character field is
$E=\Q(\sqrt{-3})$,
\cite[Table~8.2, p.~675; the $G_{34}$ discussion on p.~661]{MalleFields}.
If the period image had dimension at least sixteen, there would
be at least nineteen genuine branches, whereas
\eqref{eq-curve-euler} gives $\sum c_j=20$.
At most one branch entry could then fail to be a reflection.
All the other entries belong to $R$, and the product-one
relation puts the remaining entry in $R$ as well.
The tuple generates $H$, so $H=R$.  This contradicts
$\Q(i)\subseteq\Q(\chi_U)=E$.
This argument needs no classification of the normalizer of
$G_{34}$, and is unaffected by the correction to
\cite[(5.14)]{CohenReflection} in \cite{CohenCorrection}.

All possibilities have period image of dimension at most fifteen.
\end{proof}
\subsection{Scalar-standard coefficients in every degree}

The alternating-group exception can be excluded without a degree
bound: its permutation realization forces the variation to come
from a small pointed curve.

\begin{theorem}\label{thm-scalar-standard-all-ranks}
Let a finite-cover source over $\mathbf P^1$ have a nontrivial
irreducible complex coefficient representation $\rho$ of degree
$d\ge1$, compact cohomology multiplicity eight, and image contained
in $\C^*\operatorname{Std}(S_{d+1})$.
Its period image has complex dimension at most fifteen.
No particular character field or lower bound on the branch moving
ranks is required.
\end{theorem}

\begin{proof}
We use genuine coefficient branch points, filling in points with
identity coefficient inertia. If $d=1$, the nontrivial finite
character has ten genuine branch points by the compact Euler formula,
so its period image has dimension at most seven. Assume $d\ge2$.

Put $N=d+1$. No nonidentity permutation acts as a scalar on the
standard representation in these dimensions. Consequently the
scalar and permutation factors are unique and define homomorphisms
\[
 \rho=\kappa\otimes\operatorname{Std}(\pi),\qquad
 \pi:G\longrightarrow S_N,\quad
 \kappa:G\longrightarrow\C^*.
\]
Irreducibility makes the permutation action transitive.
Let $b$ be the number of genuine coefficient branch points and
let $m$ count those with nontrivial scalar phase. A specified
nonidentity eigenvalue of a permutation occurs at most
$\lfloor N/2\rfloor$ times: each contributing cycle has length at
least two and contributes one eigenvector. Removing the constant
line does not change that eigenspace. Each of these $m$ branches
therefore has moving rank at least $\lfloor d/2\rfloor$.
Every other genuine branch has moving rank at least one, so
\[
 2d+8=\sum_j\operatorname{rank}(\rho(g_j)-1)
 \ge b+m(\lfloor d/2\rfloor-1).
\]
If $m\ge5$, this implies
\[
 b\le2d+8-5(\lfloor d/2\rfloor-1)\le14.
\]
Indeed the final expression is $13-e$ for $d=2e$ and $15-e$
for $d=2e+1\ge3$. The branch-configuration dimension is then
$b-3\le11$. It remains to consider $m\le4$.

Let $q:Y\to\mathbf P^1$ be the connected degree-$N$ intermediate
cover defined by $\pi$. Write $\mathcal L$ for the rank-one finite
local system of $\kappa$ and $\mathcal L_Y=q^*\mathcal L$ on the
unramified locus. Compact Shapiro and the decomposition of the
permutation representation give
\begin{equation}\label{eq-standard-shapiro}
 H^1(Y,j_*\mathcal L_Y)
 =H^1(\mathbf P^1,j_*\mathcal L)\oplus H^1_\rho.
\end{equation}
Points with trivial upstairs inertia are filled in. At a branch
point, a permutation cycle of length $e$ contributes an invariant
stalk precisely when its scalar phase to the power $e$ is one;
this is precisely the extension condition for the upstairs
rank-one system. Finite pushforward and the projection formula
therefore identify the middle extensions. The resulting equality
respects Hodge structures and Gauss--Manin connections.

If $\kappa$ is nontrivial, the first summand has dimension $m-2$,
and hence the left side has dimension
\[
 n=m+6\le10.
\]
If $\mathcal L_Y$ is nontrivial, let $h$ be the genus of $Y$ and
$r$ its number of genuine character branch points. Then
$n=2h-2+r$. Finite monodromy contributes only discrete choices
over the moduli of the marked curve. For $h\ge2$ the latter has
dimension
\[
 3h-3+r=n+h-1\le\tfrac32n\le15.
\]
For $h=1$ its dimension is $r=n\le10$, and for $h=0$ it is
$r-3=n-1\le9$. If instead $\mathcal L_Y$ is trivial, then
$2h=n\le10$ and the unpointed curve moduli has dimension at most
twelve. Finally, if $\kappa$ itself is trivial, the first summand
in \eqref{eq-standard-shapiro} is zero and $Y$ has genus four,
giving dimension at most nine.

These bounds also control the selected summand $H^1_\rho$.
On a simply connected marked neighborhood it is a fixed flat
subspace, and its Hodge filtration is the intersection with the
ambient filtration. A tangent vector fixing the pointed curve
and its finite local system therefore fixes this filtration.
Additional motions of the map to $\mathbf P^1$, or of points
with trivial upstairs inertia, cannot increase its period rank.
This proves the theorem.
\end{proof}

\begin{theorem}[A coefficient-rank threshold for dominance]\label{thm-finite-cover-rank}
Let $V$ be a faithful irreducible complex representation of a finite group $G$, with nonrational character. Consider a Hurwitz family of $G$-covers whose $V$-multiplicity in first cohomology has complex dimension eight and Hodge numbers $(4,4)$. Suppose that every genuine branch monodromy has moving rank at least two. If its period image has dimension sixteen, then
\[
 \dim_{\C}V\ge26.
\]
The hypothesis concerns the branch monodromies; the group may contain reflections absent from their tuple. No descent of a complex imprimitivity system to a number field is assumed.
\end{theorem}

\begin{proof}
We first justify induction over $\C$, since it is needed even when the original coefficient representation has a smaller field of definition. If $V=\operatorname{Ind}_H^G W$ and $C$ is the covering curve, Frobenius reciprocity gives
\[
 \operatorname{Hom}_G(V,H^1(C,\C))
 \simeq\operatorname{Hom}_H(W,H^1(C,\C)).
\]
This is an isomorphism of variations of complex Hodge structures. To see the extension across the branch points, put $X=C/H$ and take the $W$-multiplicity in the finite pushforward of the constant sheaf from $C$ to $X$. A stalk at a branch point is the corresponding inertia-invariant space. Finite proper pushforward has no higher direct images and taking a finite-group isotypic part is exact, so this is the middle extension of the coefficient local system on the punctured curve. The maps on cohomology commute with the Hodge decomposition, since they come from finite sums of deck transformations.

The inducing representation $W$ is irreducible: otherwise induction of a proper subrepresentation would contradict irreducibility of $V$. It is nontrivial, since induction of the trivial representation contains constants. Its variation depends only on the finite cover $C/\ker(W)\to X$. If $r=\dim W$, $\gamma=g(X)$ and $b$ is its number of genuine coefficient branch points, the Euler formula is
\begin{equation}\label{eq-complex-cover-budget}
 8=2r(\gamma-1)+\sum_{j=1}^{b}c_j,
 \qquad c_j=r-\dim W^{g_j}\ge1.
\end{equation}
For fixed finite monodromy data the covers have finite fibres over the moduli of the marked base curve: its fundamental group has finitely many homomorphisms to the fixed finite group. Consequently the period-image dimension is at most $3\gamma-3+b$. For $r=1$ this is $\gamma+7\le12$. For $r\ge2$ it is at most
\begin{equation}\label{eq-complex-shapiro-bound}
 2r+5+(3-2r)\gamma\le2r+5.
\end{equation}
There is no unstable unmarked genus-one exception, because such a nontrivial finite system cannot have eight-dimensional cohomology. On a simply connected parameter neighborhood the Shapiro isomorphism is constant on the marked local systems. The filtration at one complex embedding determines the unitary period point, with its conjugate filtration determined by it. Thus forgetting the additional cover data does bound the original period image by \eqref{eq-complex-shapiro-bound}, without asserting number-field descent of $W$ or of a polarization on an intermediate abelian variety.

Assume for a contradiction that $d=\dim V\le24$ and the image has dimension sixteen. Rank one has already been excluded. For $d\ge2$ a positive-genus base gives image dimension at most eight, so the base is the sphere. Erase identity branch monodromies. The resulting product-one generating tuple has $b\ge19$, and
\begin{equation}\label{eq-rank25-budget}
 2d+8=\sum_{j=1}^{b}c_j\ge2b\ge38.
\end{equation}
Thus $15\le d\le24$. Some entry has moving rank two, because otherwise the sum would be at least $3b\ge57$, whereas $2d+8\le56$.

Suppose first that $G$ is imprimitive, with $t\ge2$ blocks of common dimension $r$ and $d=rt$. A block stabilizer gives an inducing representation of dimension $r$. Equation~\eqref{eq-complex-shapiro-bound} excludes $r\le5$, so $r\ge6$. Let $\sigma_j\in S_t$ be the permutation of blocks induced by the $j$th branch entry, and put $I_j=t-\#\{\text{cycles of }\sigma_j\}$. An operator cycling $\ell$ blocks has fixed space of dimension at most $r$, since a fixed vector is determined by its entry in one block. Hence $c_j\ge rI_j$. The block monodromy is transitive, and Riemann--Hurwitz for its degree-$t$ cover of the sphere gives
\[
 \sum_j I_j=2(t-1)+2\gamma'\ge2(t-1).
\]
If $J=\{j:I_j>0\}$, then $|J|\le\sum I_j$, while the other branch entries have rank at least two. Therefore
\[
 \sum c_j\ge2(b-|J|)+r\sum I_j
       \ge38+2(r-2)(t-1).
\]
Together with $d=rt$ and \eqref{eq-rank25-budget}, this implies $r+2t\ge17$. But $rt\le24$, $r\ge6$ and $t\ge2$ permit only $t=2,3,4$, for which the respective maxima of $r+2t$ are $16,14,14$. This contradiction excludes imprimitivity.

Next suppose that a tensor decomposition $V=A\otimes B$ is preserved, with $2\le a=\dim A\le s=\dim B$. For a finite-order operator $x\otimes y$, the two factors are diagonalizable up to a scalar: suitable powers of each are scalar. If $x$ is nonscalar, its eigenspaces have dimensions at most $a-1$, so the fixed space of $x\otimes y$ has dimension at most $(a-1)s$. Its moving rank is at least $s$. Since $d\ge15$, we have $s>2$, so a moving-rank-two element must have scalar $x$. Its remaining moving rank is a positive multiple of $a$, forcing $a=2$. Thus $d=2s$, with $s\le12$.

The projective action of $G$ on $A$ is nontrivial, since otherwise every subspace $\ell\otimes B$ would be invariant. A product-one generating tuple must therefore contain at least two entries nonscalar on $A$. They each have moving rank at least $s$; the other entries have rank at least two. It follows that
\[
 4s+8=\sum c_j\ge2s+2(b-2)\ge2s+34,
\]
or $s\ge13$, a contradiction. Here tensor indecomposability means that no such decomposition with both factors preserved exists; permutations of equal tensor factors are included in the convention of the classification theorem used next.

The published Theorem~7.1 and Remark~(3) of Guralnick--Saxl \cite[pp.~548--549]{GS} now apply: a finite irreducible primitive tensor-indecomposable complex group of degree greater than ten containing a moving-rank-two element is, up to scalars, the deleted permutation representation of the alternating or symmetric group. The other natural large-degree cases in that theorem have defining positive characteristic, and its exceptional characteristic-zero degrees are at most ten. Thus every element of $G$ has the form
\[
 g=\lambda\operatorname{Std}(\pi),\qquad\pi\in S_{d+1}.
\]
The scalar is unique, since no nonidentity permutation acts as a scalar on the deleted representation in these degrees. It therefore defines a character of $G$. If this character were trivial, the representation would have rational character. There are consequently at least two branch entries with $\lambda\ne1$.

A nonidentity eigenvalue of a permutation on $d+1$ letters has multiplicity at most $\lfloor(d+1)/2\rfloor$: each contributing cycle has length at least two and contributes one eigenvector. Removing the constant line does not change such an eigenspace. Each of the two nontrivial scalar entries thus has moving rank at least $\lfloor d/2\rfloor$. The branch budget gives
\[
 2d+8\ge2\lfloor d/2\rfloor+2(b-2)
       \ge2\lfloor d/2\rfloor+34.
\]
For even $d$ this forces $d\ge26$, and for odd $d$ it forces $d\ge25$. Both contradict $d\le24$. It remains to exclude $d=25$.

\paragraph{The degree-twenty-five case.}
The base is again the sphere, $b\ge19$, and $\sum c_j=58$. If the
representation is imprimitive, its block rank is either one or five.
The Shapiro bounds above give period-image dimension at most twelve
or fifteen, respectively. Thus $G$ is primitive. We show that a
primitive finite group of degree twenty-five with an element moving
at most four dimensions lies in
$\C^*\operatorname{Std}(S_{26})$.

First consider a preserved tensor structure. Its only nontrivial
factorization is $5\cdot5$. A nonscalar pure tensor has every
 eigenspace of dimension at most $4\cdot5=20$, by the eigenspace
argument above. A factor-interchanging operator has the form
$(A\otimes B)\tau$, with $\tau$ interchanging the factors. It is
conjugate to $(I\otimes C)\tau$, $C=BA$, whose square is
$C\otimes C$. Finite order makes $C$ semisimple. In a diagonal basis
there are five diagonal lines and ten two-dimensional off-diagonal
blocks. Each block contributes at most one vector to any fixed
 eigenspace. Its eigenspaces therefore have dimension at most fifteen.
Neither tensor case contains an element moving at most four dimensions.

The structural reduction in the proof of
\cite[Theorem~7.1, p.~549]{GS} applies to a primitive group with no
such tensor structure. If its Fitting subgroup is noncentral, it is
of extraspecial type, and four conjugates of a nonscalar element
 generate a subgroup containing a nontrivial scalar. Their fixed
spaces have zero intersection, so that element moves at least
$25/4$ dimensions. Otherwise there is a quasisimple normal subgroup
$E$ acting irreducibly on $V$. Indeed a nontrivial multiplicity space
or more than one commuting simple factor would give a tensor
structure. This representation of the matrix group $E$ is faithful.

Hiss--Malle's characteristic-zero classification
\cite[Theorem~1 and Table~2, pp.~22 and 31]{HissMalle}, with its
complete corrected table \cite[pp.~95--96 and 102]{HissMalleCorrection},
gives exactly the following degree-twenty-five possibilities:
\[
 E=A_{26},\quad \operatorname{PSL}_2(25),\quad
 \operatorname{PSL}_2(49),\quad \operatorname{PSp}_4(7).
\]
The alternating representation is deleted permutation. The two
$\operatorname{PSL}_2$ degrees are $q$ and $(q+1)/2$; the only other
ordinary row is $\operatorname{PSp}_4(7)$. The degree-twenty-five row
for ${}^3D_4(2)$ is in characteristic three and does not apply.

Here is the generation estimate, including scalar and outer lifts.
For a nonscalar $g$ with a nonzero fixed space, let $m$ be its
projective order, choose a prime $p\mid m$, and put $x=g^{m/p}$.
Then $x$ has projective order $p$. The scalar $x^p$ fixes every fixed
vector of $g$, so it is the identity. Thus $x$ has prime order and
moves no more dimensions than $g$. If $\alpha$ conjugates of its
induced automorphism generate a group containing $E/Z(E)$, the
intersection of the corresponding fixed spaces on $V$ is zero.
Otherwise their projective group would preserve a line, contradicting
irreducibility of $E$. Consequently
\[
 25\le\alpha\operatorname{rank}(x-I).
\]
For both $\operatorname{PSL}_2$ groups,
\cite[Lemma~3.1, pp.~527--529]{GS} gives $\alpha\le4$, including
field and diagonal automorphisms. For $\operatorname{PSp}_4(7)$,
\cite[Theorem~4.3, p.~534]{GS} gives $\alpha\le5$; its transvection
exception has the smaller value four. These bounds exclude an
 element moving at most four dimensions. The automorphism is
nontrivial, since an element centralizing the irreducible $E$ is
scalar, and a nonidentity scalar has no fixed vectors.

It remains that $E=\operatorname{Std}(A_{26})$. Its automorphism group
is $S_{26}$, and Schur's lemma then gives the full normalizer
$\C^*\operatorname{Std}(S_{26})$. This proves the claimed normalizer
assertion. In the branch tuple some entry moves at most three
 dimensions, since otherwise $58\ge4b\ge76$; hence it applies here.

Write each branch entry as $\lambda_j\operatorname{Std}(\pi_j)$.
A scalar phase outside $\{1,-1\}$ has finite order $k\ge3$, and a
fixed vector requires a cycle of $\pi_j$ whose length is divisible
by $k$. Therefore its moving rank is at least
\[
 25-\lfloor26/k\rfloor\ge17.
\]
If every scalar phase belonged to $\{1,-1\}$, the generated group
would have rational character. At least one phase is outside this
set; the product-one relation forces at least two. The remaining
branches each have moving rank at least two, giving
\[
 58=\sum c_j\ge2\cdot17+2(b-2)\ge68,
\]
a contradiction. This excludes degree twenty-five and proves the
 stated threshold.
\end{proof}

\begin{corollary}\label{cor-inducing-threshold}
Under the hypotheses of Theorem~\ref{thm-gaussian-reflections}, if the period image has dimension sixteen, every complex inducing block has dimension at least $26$. In particular an imprimitive coefficient representation has dimension at least $52$.
\end{corollary}
\begin{proof}
For $V=\operatorname{Ind}_H^G U$, the formula for an induced character gives $\Q(\chi_V)\subseteq\Q(\chi_U)$. The compact multiplicity spaces for $V$ and $U$ give the same period variation by Frobenius reciprocity, as in Theorem~\ref{thm-finite-cover-rank}. Theorem~\ref{thm-gaussian-reflections} applied to $U$ excludes reflections in its faithful image. Apply Theorem~\ref{thm-finite-cover-rank}. A proper block system has at least two blocks.
\end{proof}
\subsection{The branch budget for ordered tensor factors}

A fixed tensor factor imposes a further branch budget in every degree,
independently of the character field.

\begin{proposition}\label{prop-ordered-tensor48}
Suppose a finite irreducible coefficient representation
$V=A\otimes B$, with $2\le a=\dim A\le b=\dim B$, preserves this
ordered tensor decomposition.  If a sphere-cover family has compact
cohomology multiplicity eight and period image of dimension sixteen,
then
\[
 2ab+8\ge(a+1)b+18a-a^2,\qquad ab\ge48.
\]
The assertion does not cover elements permuting tensor factors.
\end{proposition}

\begin{proof}
Let $g_1,\ldots,g_N$ be the nonidentity branch matrices.  They generate
the coefficient image, have product one, and $N\ge19$.
Choose a representative $x_i$ of their projective action on $A$,
scaled so that a largest eigenspace has eigenvalue one.  Put
\[
 \ell_i=a-\dim\ker(x_i-1),\qquad L=\sum_i\ell_i.
\]
Finite projective order makes each $x_i$ diagonalizable.  The product
of these representatives is scalar.  The projective action on $A$
is irreducible, since a proper invariant subspace would tensor with
$B$ to a proper invariant subspace of $V$.

Delete the scalar $x_i$.  At least two entries remain: a single
nonscalar matrix cannot have scalar product.  If $L\le a$, the
intersection of the fixed spaces of all but the last remaining
entry has dimension at least the positive moving rank of that last
entry.  It is nonzero and proper.  All preceding entries fix it
pointwise; the scalar product relation makes the last entry scalar
on it.  This contradicts irreducibility.  Thus $L\ge a+1$.

Write $c_i=\operatorname{rank}(g_i-1)$.  If $\ell_i>0$, an eigenspace
of the $B$ component matches at most one eigenspace of $x_i$, of
dimension at most $a-\ell_i$.  Hence $c_i\ge b\ell_i$.
If $\ell_i=0$, the nonidentity matrix $g_i$ moves at least one whole
$A$ factor, so $c_i\ge a$.  With $r$ the number of positive $\ell_i$,
we have $r\le L$, and therefore
\[
 \sum_i c_i\ge bL+a(N-r)
    \ge aN+(b-a)L
    \ge19a+(b-a)(a+1).
\]
The Euler equality $\sum_i c_i=2ab+8$ proves the first inequality.
Rearranging it gives $(a-1)b\ge18a-a^2-8$.
For $a=2,3,4,5,6$, the least possible $b$ is respectively
$24,19,16,15,13$, giving products $48,57,64,75,78$.
For $a\ge7$, the product is already at least $49$.
This proves the degree bound.  Equality at $(a,b)=(2,24)$ is only
a numerical possibility, with no group or cover existence implied.
\end{proof}

\subsection{Small ordered tensor factors}

\begin{theorem}\label{thm-ordered-small-factors78}
Let a finite irreducible complex coefficient representation
preserve an ordered decomposition $V=A\otimes B$, where
$2\leq a=\dim A\leq5$ and $r=\dim B\geq2$.
If its compact coefficient multiplicity has dimension eight
and its period image has dimension sixteen, then
\begin{equation}\label{eq-small-factor-main}
                         (a-1)r\geq2a(18-a)-8.
\end{equation}
In particular,
\[
\begin{array}{c|rrrr}
 a&2&3&4&5\\ \hline
 r\text{ at least}&56&41&35&31\\
 \dim V\text{ at least}&112&123&140&155
\end{array}
\]
No character-field or primitivity hypothesis is imposed.
Every nontrivial ordered tensor source of this kind, with
arbitrary factor dimensions, has total coefficient degree
at least seventy-eight.
\end{theorem}

\begin{proof}
Fix $a\in\{2,3,4,5\}$ and choose a counterexample to
\eqref{eq-small-factor-main} with minimal $r$.
The general curve bound excludes positive genus, so the base
is a sphere. The full inequality of Proposition~\ref{prop-ordered-tensor48}
excludes smaller second factors, including $r<a$ after
interchanging the factors.  Thus the counterexample ranges are
\[
\begin{array}{c|rrrr}
 a&2&3&4&5\\ \hline
 r\text{ at least}&24&19&16&15\\
 r\text{ at most}&55&40&34&30.
\end{array}
\]
There are $N\geq19$ genuine branches
and their moving-rank sum is $2ar+8$.

Let $\delta_j$ be the projective moving rank of a branch on
$A$, set $K=\sum\delta_j$, and let $t$ count its positive
terms.  The normalized projective entries have scalar product
and act irreducibly.  Their fixed spaces give
\begin{equation}\label{eq-small-factor-projective}
                         K\geq a+\max_j\delta_j.
\end{equation}
Indeed, place a chosen nonscalar entry last by cyclically
reordering the scalar product relation, and normalize every
entry so that a largest eigenspace has eigenvalue one.
If the other fixed spaces had total codimension less than
$a$, their intersection would be nonzero and proper.
The preceding entries fix it pointwise; the scalar product
relation makes the last entry scalar on it.
This contradicts irreducibility.

At a nonscalar-$A$ branch write its coefficient moving rank as
$r\delta_i+f_i$, where $f_i\geq0$, and put $F=\sum f_i$.
At a scalar-$A$ branch absorb its scalar into $B$, writing
$I_A\otimes y_j$, and put
$s_j=\operatorname{rank}(y_j-1)$, $S=\sum s_j$.
Then
\begin{equation}\label{eq-small-factor-budget}
 F+aS=(2a-K)r+8,\qquad
 F\leq(2a-K)r+8-a(19-t).
\end{equation}
The weaker inequality
$2ar+8\geq aN+(r-a)K$, together with the counterexample
ranges, leaves only
\[
\begin{array}{c|c}
 a&K\\ \hline
 2&3\\
 3&4,5\\
 4&5,6\\
 5&6,7,8.
\end{array}
\]

If every scalar-$A$ branch had $s_j\geq2$, then $r>2a$
and $t\leq K$ would give
\[
 2ar+8\geq rK+2a(N-t)
       \geq2aN+(r-2a)K
       \geq(a+1)r+2a(18-a).
\]
This is exactly \eqref{eq-small-factor-main}, a contradiction.
Thus some $y_j$ is a complex reflection.

Take the normal closure of the actual $I_A\otimes y_j$
reflection elements inside the coefficient group.
It has the form $I_A\otimes R$, with $R$ a finite reflection
group on $B$.  Its common fixed part is zero by irreducibility,
and its irreducible reflection components are permuted
transitively.  More than one component induces the complete
multiplicity variation from $A\otimes B_1$ by compact Shapiro.
If $\dim B_1\geq2$, this contradicts minimality of $r$;
if $\dim B_1=1$, the induced coefficient has rank $a$,
whose general period bound is $2a+5\leq15$.
Therefore $R$ is irreducible of rank at least fifteen.

The finite reflection classification leaves a monomial group
or $W(A_r)$.  The monomial normalizer preserves its unique
coordinate-line system in these ranks
\cite[Lemma~(2.7)]{CohenReflection}, and would again induce
from rank $a$.  Consequently $R=W(A_r)$.
The type-$A$ normalizer gives unique actual finite
homomorphisms
\[
 g=u_g\otimes\operatorname{Std}(w_g),\qquad w_g\in S_{r+1}.
\]
Here $u$ is irreducible and the permutation quotient is
transitive.  Projective faithfulness of the deleted permutation
representation ensures that both assignments are homomorphisms.

At a scalar-$A$ branch with $u=\lambda I_A$, $\lambda\ne1$,
the relevant nonidentity permutation eigenspace has dimension
at most $\lfloor(r+1)/2\rfloor$.
Its coefficient moving rank is at least $a\lfloor r/2\rfloor$.
All branches would then give
\[
 2ar+8\geq rK+a(N-t-1)+a\lfloor r/2\rfloor
       \geq(a+1)r+a(17-a)+a\lfloor r/2\rfloor.
\]
The right side minus the left side is at least, respectively,
\[
                  21,\quad(65-r)/2,\quad42-r,
                  \quad(99-3r)/2.
\]
Each is positive in its counterexample range.
Hence every scalar-$A$ branch has actual $u=I_A$.

We next prove that the actual moving ranks
$k_i=\operatorname{rank}(u_i-1)$ satisfy
\begin{equation}\label{eq-small-factor-actual-ranks}
                              \sum k_i\leq10.
\end{equation}
For $a=2$, there are exactly three nonscalar branches, so
the sum is at most six.
For $a\geq3$, set $e_i=k_i-\delta_i\geq0$.
The following elementary spectral calculation supplies the
remaining cases.

Let $m_0=a-k_i$ be the multiplicity of eigenvalue one and
let $p_1\geq p_2\geq\cdots$ be the multiplicities of the
distinct nonidentity eigenvalues.  Put
$T=a-\delta_i=\max(m_0,p_1)$, so $e_i=T-m_0$.
On a permutation cycle of length $q$, the fixed dimension is
at most $m_0$ plus the largest $q-1$ of the $p_j$.
Let $\beta$ be the maximum of this bound divided by $q$.
The full degree-$(r+1)$ permutation tensor has fixed
dimension at most $\beta(r+1)$; deleting its trivial summand
removes $m_0$ fixed dimensions.  Thus
\begin{equation}\label{eq-small-factor-spectral}
                         f_i\geq(T-\beta)(r+1)-e_i.
\end{equation}
Using $\delta_i\leq K-a$, the small multiplicity partitions
give the seven uniform bounds $f_i\geq\mu_{a,K}(r)e_i$
displayed below.  The last two columns show the resulting
contradiction if $\sum k_i\geq11$, since then
$\sum e_i\geq11-K$:
\[
\begin{array}{c|c|c|c|c}
 a&K&\mu_{a,K}(r)&F\text{ at least}&F\text{ at most}\\ \hline
 3&4&(r-1)/2&7(r-1)/2&2r-37\\
 3&5&(r-3)/4&6(r-3)/4&r-34\\
 4&5&(r-1)/2&3(r-1)&3r-48\\
 4&6&(r-2)/3&5(r-2)/3&2r-44\\
 5&6&(r-1)/2&5(r-1)/2&4r-57\\
 5&7&(4r-5)/9&4(4r-5)/9&3r-52\\
 5&8&(r-2)/3&r-2&2r-47
\end{array}
\]
The upper bounds use \eqref{eq-small-factor-budget} and
$t\leq K$.  Each lower bound is strictly greater than its
upper bound on the indicated counterexample range.

Here are the partitions verifying every spectral row.
When $\delta_i=1$, the multiplicity partition is $(a-1,1)$.
If $e_i>0$, either $m_0=1$ or $m_0=0$; formula
\eqref{eq-small-factor-spectral} gives
$f_i\geq e_i(r-1)/2$ for $a\geq3$.
For $a=3$, $\delta_i=2$, positive excess requires three
distinct nonidentity eigenvalues; then $\beta\leq3/4$ and
$f_i\geq(r-3)/4$.
For $a=4$, $\delta_i=2$, the remaining positive-excess
partitions are
$(m_0;p)=(1;2,1),(0;2,2),(0;2,1,1)$.
The worst ratio is $(r-2)/3$, obtained from
$(0;2,2)$ with $\beta=4/3$ and $e_i=2$.
For $a=5$, $\delta_i=2$, the possibilities are
$(2;3),(1;3,1),(0;3,2),(0;3,1,1)$.
The worst ratio is $(4r-5)/9$, from $(0;3,2)$ with
$\beta=5/3$, $e_i=3$.
Finally, for $a=5$, $\delta_i=3$, they are
$(1;2,2),(1;2,1,1),(0;2,2,1),(0;2,1,1,1)$.
The worst ratio is $(r-2)/3$: the first and third of these
have $(\beta,e_i)=(5/3,1),(4/3,2)$, respectively.
These lists exhaust the positive-excess possibilities;
for $e_i=0$ use $f_i\geq0$.
Missing specified roots of unity only decrease fixed dimensions.
This proves \eqref{eq-small-factor-actual-ranks}.

Let $\mathcal L_u$ be the actual finite rank-$a$ local
system.  Its irreducibility makes its compact first-cohomology
dimension
\[
                         n_u=\sum k_i-2a\geq0.
\]
Let $q:Y\longrightarrow\mathbf P^1$ be the connected
degree-$(r+1)$ cover defined by $w$.
The permutation decomposition gives, as compact cohomology
variations,
\begin{equation}\label{eq-small-factor-compact-shapiro}
 H^1(Y,j_*q^*\mathcal L_u)
   =H^1(\mathbf P^1,j_*\mathcal L_u)\oplus H^1_V.
\end{equation}
To check the extensions at a branch point, a permutation
cycle of length $e$ has invariant induced sections determined
exactly by $\operatorname{Fix}(u_j^e)$, the upstairs extension
stalk.  Finite proper pushforward then gives
\eqref{eq-small-factor-compact-shapiro}; no commutation of
tensor product with separate middle extensions is assumed.

The left side has dimension
$M=8+n_u=8+\sum k_i-2a\leq18-2a$.
If $Y$ has genus $h$, its pullback local system has $b$
genuine branches, and its invariant subspace has dimension $s$,
then the compact Euler formula is
\[
 M=2a(h-1)+\sum_y\operatorname{rank}(T_y-1)+2s,
 \qquad b\leq M-2a(h-1)-2s.
\]
In genus zero the marked-curve dimension is at most
$M+2a-3=5+\sum k_i\leq15$.
In genus one it is at most $M\leq14$, or one when unmarked.
In higher genus it is at most
$M+(3-2a)(h-1)-2s<16$.
This also covers a reducible upstairs local system.
Finite monodromy supplies only discrete choices, and a fixed
flat summand cannot increase period rank.
Thus the selected multiplicity cannot have period-image
dimension sixteen, completing the proof of
\eqref{eq-small-factor-main}.

For the final assertion, write an ordered factorization with
$a\leq b$.  The cases $a=2,3,4,5$ have the lower degrees
in the theorem's table.
The full ordered inequality gives $b\geq13,12,11,10$ for
$a=6,7,8,9$, yielding degrees $78,84,88,90$.
If $a\geq10$, the degree is at least $100$.
The least remaining numerical possibility is therefore $78$.
\end{proof}

These are necessary restrictions.  No coefficient source at
a boundary degree, integral principal polarization, or
algebraic Weil detector is asserted.

\subsection{Primitive ordered tensor coefficients below one hundred}

Primitivity permits a further uniform spectral estimate. Unlike
Theorem~\ref{thm-ordered-small-factors78}, the following result
uses primitivity, but it imposes no character-field condition.

\begin{proposition}\label{prop-primitive-ordered100}
Let $G\subset\mathrm{GL}(V)$ be finite, irreducible and primitive,
and suppose that it preserves an ordered decomposition
$V=A\otimes B$ with both factors of dimension at least two.
If a finite-cover family has compact $V$-multiplicity eight
and period image of dimension sixteen, then $\dim V\geq100$.
\end{proposition}

\begin{proof}
Suppose $d=\dim V<100$, and order the dimensions as
$2\leq a=\dim A\leq r=\dim B$. The general positive-genus
bound gives a sphere base. Write $N\geq19$ for the number
of genuine coefficient branches; their moving ranks sum to
$2ar+8$. Theorem~\ref{thm-ordered-small-factors78} excludes
$a\leq5$, while $a\geq10$ would give $d\geq100$.
The inequality of Proposition~\ref{prop-ordered-tensor48}
leaves exactly the following ranges:
\[
\begin{array}{c|cccc}
 a&6&7&8&9\\ \hline
 r&13\text{--}16&12\text{--}14&11,12&10,11.
\end{array}
\]
Let $\delta_i$ be the projective moving rank on $A$, and put
\[
 K=\sum_i\delta_i,\qquad D=\max_i\delta_i,
 \qquad t=\#\{i:\delta_i>0\}.
\]
The fixed-space argument of \eqref{eq-small-factor-projective}
gives $K\geq a+D$, and $t\leq K-D+1\leq K$.

A nonscalar-$A$ branch moves at least $r$ dimensions.
If no scalar-$A$ branch is an actual $I_A\otimes y$ with
$y$ a reflection, then every scalar-$A$ branch moves at least
$2a$ dimensions. But in every displayed pair
\[
                 19\min(r,2a)>2ar+8.
\]
Thus there is such a reflection. The normal closure of these
actual elements is $I_A\otimes R$, with $R$ a finite
reflection group on $B$. Its common fixed part is zero,
and its irreducible reflection components are permuted by $G$.
More than one component would give a nontrivial imprimitivity
system $A\otimes B_j$, so $R$ is irreducible.
In ranks $r\geq10$ the reflection classification leaves a
monomial group or $W(A_r)$. In the monomial case its normalizer
preserves the unique coordinate-line system
\cite[Lemma~(2.7), in ranks at least five]{CohenReflection},
again contradicting primitivity. Hence $R=W(A_r)$.
As in the proof of Theorem~\ref{thm-ordered-small-factors78},
the type-$A$ normalizer gives actual finite homomorphisms
\[
                    g=u_g\otimes\operatorname{Std}(w_g),
                    \qquad w_g\in S_{r+1},
\]
with $u$ irreducible of degree $a$.

If a scalar-$A$ branch has actual $u=\lambda I_A$ with
$\lambda\ne1$, its moving rank is at least
$a\lfloor r/2\rfloor$. Combining this with the ordinary
ordered budget would give
\[
 2ar+8\geq(a+1)r+a(18-a)+a(\lfloor r/2\rfloor-1).
\]
The right side exceeds the left by at least twenty-one in
the displayed ranges. Thus every scalar-$A$ branch has
actual $u=I_A$.

For a nonscalar branch put
\[
 k_i=\operatorname{rank}(u_i-1),\quad
 e_i=k_i-\delta_i\geq0,\quad T_i=a-\delta_i.
\]
Here $T_i$ is the largest eigenspace multiplicity and the
multiplicity of eigenvalue one is $T_i-e_i$.
Write its coefficient moving rank as $r\delta_i+f_i$, with
$f_i\geq0$. We claim the uniform estimate
\begin{equation}\label{eq-primitive-tensor-spectral}
                  f_i\geq e_i\frac{T_i r-a}{a+T_i}.
\end{equation}
Suppress the index. A permutation cycle of length $q$
contributes at most
\[
 C_q\leq\min(a,qT-e)
\]
fixed vectors to the full permutation tensor: it sees at most
$q$ eigenvalues of $u$, including eigenvalue one of multiplicity
$T-e$, while each other multiplicity is at most $T$.
Consequently
\[
 \beta:=\max_{q\geq1}\min(a/q,T-e/q)
            \leq\frac{aT}{a+e}.
\]
The final inequality follows by intersecting the decreasing
function $a/q$ and the increasing function $T-e/q$; it also
holds for $e=0$. Removing the constant permutation summand
removes $T-e$ fixed dimensions, so
\[
 f\geq(T-\beta)(r+1)-e
   \geq\frac{eT(r+1)}{a+T}-e
   =e\frac{Tr-a}{a+T},
\]
where $e\leq T$ was used. This proves the claim.

Put $F=\sum f_i$ and $E=\sum e_i$. The remaining genuine
branches, with $u_i=I_A$, cost at least $a$, whence
\[
 F\leq(2a-K)r+8-a(19-t)
   \leq(2a-K)(r-a)+8-a(19-2a).
\]
For $a=6,7,8,9$ the final constant is respectively
$-34,-27,-16,-1$. Since $F\geq0$ and $r\geq a$, we have
$K\leq2a-1$. Set $h=2a-K$, so $1\leq h\leq a-1$.
The inequality $K\geq a+D$ gives $T_i\geq h$.
The actual irreducible rank-$a$ system $u$ has no invariants
or coinvariants; its compact Euler identity gives
\[
 0\leq\dim H^1_{\rm par}(\mathbf P^1,u)
        =\sum_i k_i-2a=E-h.
\]
Thus $E\geq h$. Since $(Tr-a)/(a+T)$ is positive and
increasing in $T$ in these ranges,
\[
 \frac{h(hr-a)}{a+h}\leq F
                \leq hr+8-a(19-2a+h).
\]
The difference of the rightmost and leftmost bounds is
\[
 H(a,r,h)=a\left(\frac{h(r+1-a-h)}{a+h}-(19-2a)\right)+8.
\]
Its maxima over the indicated integer ranges are
\[
\begin{array}{c|c|c|c}
 a&r&h&\max H(a,r,h)\\\hline
 6&13\text{--}16&1\text{--}5&-86/5\\
 7&12\text{--}14&1\text{--}6&-33/2\\
 8&11,12&1\text{--}7&-56/5\\
 9&10&1\text{--}8&-1/10\\
 9&11&3\text{--}8&-1.
\end{array}
\]
These values follow by substitution at the largest $r$ in
each row, since $H$ increases with $r$, and at the listed
integer $h$ values. They are all negative.

Only $(a,r,h)=(9,11,1),(9,11,2)$ remain.
Retaining $t\leq K-D+1$ in the budget gives
\[
                          F\leq2h+8-9D.
\]
If $D\geq2$ this is negative, so $D=1$ and every $T_i=8$.
Now \eqref{eq-primitive-tensor-spectral} gives
\[
                          F\geq79E/17\geq79h/17.
\]
For $h=1,2$ this exceeds the respective upper bounds one
and three. All possible pairs have been excluded.
\end{proof}

\subsection{Permuted tensor powers}
\label{subsec-permuted-tensor-powers}

An ordered tensor decomposition is not needed for the next
restriction.  It treats a tensor power whose factors may be
permuted by the coefficient group.

\begin{lemma}[Moving ranks in a tensor power]
\label{lem-permuted-tensor-moving-rank}
Let $V=(\mathbf C^a)^{\otimes t}$, with $a,t\geq2$ and
$d=a^t$.  Suppose a finite subgroup of $\operatorname{GL}(V)$
preserves this tensor decomposition, allowing permutations of the
$t$ factors.  Every nonidentity element $g$ satisfies
\[
 \operatorname{rank}(g-1)\geq
 \begin{cases}
 d/4,&a=2,\\
 d/a,&a\geq3.
 \end{cases}
\]
More precisely, if its factor permutation is nontrivial, every
eigenspace of $g$ has dimension at most $d(a+1)/(2a)$.
\end{lemma}

\begin{proof}
Write $g=(A_1\otimes\cdots\otimes A_t)\pi$, where $\pi$
permutes the factors.  First suppose that $\pi=1$.
Some power of $g$ is the identity.  A tensor product of invertible
linear maps can be scalar only when each factor is scalar:
fix nonzero vectors in the other factors and compare the images
of arbitrary vectors in the remaining factor.  Thus a common
positive power of every $A_j$ is scalar.  Each $A_j$ is therefore
semisimple over $\mathbf C$.  If some $A_j$ is nonscalar, its
largest eigenspace has dimension at most $a-1$.  For semisimple
maps $P,Q$, the largest eigenspace of $P\otimes Q$ has dimension
at most the largest eigenspace dimension of $P$ times $\dim Q$;
this follows by summing the dimensions of the $Q$-eigenspaces
paired with each eigenvalue of $P$.  Consequently every eigenspace
of $g$ has dimension at most $(a-1)d/a$.  If instead all the
$A_j$ are scalar, $g$ is a scalar; since $g\ne1$, its moving
rank is $d$.

Now choose a cycle of length $\ell\geq2$ in $\pi$.
Conjugating by a tensor product of changes of basis makes the
operator on these factors a cyclic shift with one return map
$P=A_{j_\ell}\cdots A_{j_1}$.  Since a power of $g$ is the
identity, a power of $P$ is scalar, by the same elementary tensor
observation.  Diagonalize $P$ and use the corresponding tensor
basis on these $\ell$ factors.  The cycle operator permutes the
$a^\ell$ basis words by cyclic rotation and multiplies them by
nonzero scalars.  On each orbit of words it is a weighted cyclic
permutation matrix, whose characteristic polynomial is
$X^q-c$ for some $c\ne0$.  Its eigenvalues are simple.
Thus the multiplicity of any eigenvalue is at most the number
of cyclic-rotation orbits of words.

There are exactly $a$ fixed words, and each remaining orbit has
at least two words.  The number of orbits is therefore at most
\[
 a+\frac{a^\ell-a}{2}=\frac{a^\ell+a}{2}
       \leq\frac{a+1}{2a}\,a^\ell.
\]
Operators associated to distinct cycles form a tensor product.
Each has a scalar positive power, and hence is semisimple.
The eigenspace bound for tensor products used above extends the
last estimate to $d(a+1)/(2a)$ for the whole operator $g$.
Its moving rank is at least $d(a-1)/(2a)$.
Combining the two permutation cases gives
$d\min\{1/a,(a-1)/(2a)\}$, which is the displayed bound.
\end{proof}

\begin{proposition}[A restriction on transitive tensor-power sources]
\label{prop-permuted-tensor100}
Let a finite-cover family have a nontrivial irreducible complex
coefficient representation on $(\mathbf C^a)^{\otimes t}$,
where $a,t\geq2$, and suppose its finite coefficient group
preserves this tensor decomposition up to permutation.
Assume that the compact first-cohomology multiplicity has
complex dimension eight.  If its period image has dimension
sixteen, then
\[
                         a\geq10,\qquad a^t\geq100.
\]
No character-field assumption is needed.  For the tensor powers
of dimensions $27=3^3$ and $32=2^5$, the period-image dimensions
are at most three and six, respectively.
\end{proposition}

\begin{proof}
At positive base genus the Euler-characteristic and
marked-curve bound \eqref{eq-complex-shapiro-bound} is at most
eight, so a sixteen-dimensional image requires a sphere base.
Let $b$ be its number of genuine coefficient branch points.
The compact Euler characteristic and
Lemma~\ref{lem-permuted-tensor-moving-rank} give
\[
 2d+8=\sum_{j=1}^b\operatorname{rank}(g_j-1),\qquad
 b\leq\begin{cases}
 8+32/d,&a=2,\\
 2a+8/a^{t-1},&a\geq3.
 \end{cases}
\]
The period-image dimension is at most $b-3$.
If $a=2$, then $d\geq4$ and $b\leq16$.
If $3\leq a\leq9$, then $t\geq2$ and
$2a+8/a^{t-1}\leq2a+8/a$.
The latter function is increasing on $[3,9]$ and is less than
$19$ at $a=9$.  Hence its integral upper bound for $b$ is at
most $18$, again excluding dimension sixteen.
This proves $a\geq10$, and $t\geq2$ then gives $d\geq100$.
For $a=3,t=3$, the bound is
$b\leq\lfloor62/9\rfloor=6$; for $a=2,t=5$, it is
$b\leq72/8=9$.  Positive-genus bases cannot improve these two
bounds: in genus one the rank estimates give respectively
$b=0$ (incompatible with the Euler characteristic) and
$b\leq1$, while higher genus is impossible because $2d>8$.
The stated period bounds three and six follow.
\end{proof}

\subsection{A normal subgroup of class two}

The commutator estimate applies to more than extraspecial groups.
It also covers the cyclic-center groups of symplectic type that
occur in primitive linear-group structure theorems.

\begin{proposition}\label{prop-extraspecial-cover-obstruction}
Let $G\subset\mathrm{GL}(V)$ be finite, let
$d=\dim_{\mathbf C}V\geq26$, and suppose that $G$ has a normal
subgroup $E$ such that $[E,E]\subseteq Z(E)$ and $V|_E$ is
irreducible.  A finite-cover family with coefficient
representation $V$ and compact cohomology multiplicity eight
has period-image dimension at most six.  For a sphere base the
bound is
\[
 \left\lfloor8+\frac{32}{d}\right\rfloor-3\leq6.
\]
\end{proposition}

\begin{proof}
Irreducibility and faithfulness make every nonidentity element of
$Z(E)$ a nonidentity scalar.  If $e\notin Z(E)$, choose $t\in E$
with $[t,e]=z\ne1$.  The class-two hypothesis makes $z$ central,
so it acts by a scalar $\zeta\ne1$.  Consequently
\[
 \operatorname{tr}(e)=\operatorname{tr}(tet^{-1})
   =\zeta\operatorname{tr}(e),\qquad
 \operatorname{tr}(e)=0.
\]
Since $e$ has finite order, its eigenvalues have modulus one, and
\[
 d=d-\operatorname{Re}\operatorname{tr}(e)
       \leq2\operatorname{rank}(e-1).
\]
A nonidentity central element moves all $d$ dimensions.
Thus every nonidentity element of $E$ has moving rank at least
$d/2$.

For a nonscalar $g\in G$, Schur's lemma gives $t\in E$ with
$[g,t]\ne1$.  Normality puts this commutator in $E$.  The rank
inequality
\[
 \frac d2\leq\operatorname{rank}([g,t]-1)
       \leq2\operatorname{rank}(g-1)
\]
therefore gives moving rank at least $d/4$ for $g$.
Nonidentity scalars satisfy the same lower bound.
This is the normal-subgroup support argument of
\cite[Lemma~3.1]{DuyanHalasiPodoskiRandomBases}, with its
elementary proof included here.

At base genus $\gamma$, with $b$ genuine coefficient branches,
the Euler formula is
\[
 8=2d(\gamma-1)+\sum_{j=1}^b c_j,
 \qquad c_j\geq d/4.
\]
Genus at least two is impossible because $2d>8$.
At genus one, $b\leq\lfloor32/d\rfloor\leq1$, and the
pointed-curve dimension is at most one, including an unmarked
elliptic base.  At genus zero,
$bd/4\leq2d+8$, and the dimension bound $b-3$ gives the result.
\end{proof}

The irreducibility of $V|_E$ remains essential to this argument.
A normal subgroup acting with multiplicity need not have scalar
centralizer.  No assertion about such a restriction is made in
this proposition.

\begin{lemma}\label{lem-conjugate-generation-support}
Let $G\subset\mathrm{GL}(V)$ be finite, and suppose that
$L\triangleleft G$ is quasisimple with $V|_L$ irreducible of dimension
$d>1$.  Put $S=L/Z(L)$.  Suppose that, for every nonidentity automorphism
$x\in\operatorname{Aut}(S)$ induced by $G$, at most $a$ conjugates of $x$
in $\langle S,x\rangle$ generate a subgroup containing $S$.
Then every nonidentity $g\in G$ has
\[
 \operatorname{rank}(g-1)\ge d/a.
\]
\end{lemma}

\begin{proof}
The kernel of the conjugation map $G\longrightarrow\operatorname{Aut}(S)$
consists of scalars.  Indeed, an element in this kernel has central
commutators with $L$; perfectness makes those commutators trivial, and
Schur's lemma then applies.  Thus $G/Z(G)$ identifies with an almost
simple subgroup of $\operatorname{Aut}(S)$ containing $S$.

Let $g$ be nonscalar and choose at most $a$ conjugates $g_1,\ldots,g_t$
whose images generate a subgroup containing $S$.  If
$H=\langle g_1,\ldots,g_t\rangle$, then $HZ(G)$ contains $L$.
Since $L$ is perfect and $Z(G)$ is central,
\[
 L=[L,L]\subset[HZ(G),HZ(G)]=[H,H]\subset H.
\]
Consequently $V^H=0$.  The intersection of the $t$ fixed spaces of the
$g_i$ is therefore zero, and the codimension inequality gives
\[
 d\le\sum_{i=1}^t\operatorname{rank}(g_i-1)
   =t\operatorname{rank}(g-1)\le a\operatorname{rank}(g-1).
\]
A nonidentity scalar has moving rank $d$, so it also satisfies the
assertion.
\end{proof}

\begin{lemma}[Nonreal phases above a real normal representation]
\label{lem-real-model-phase}
Let $G\subset\mathrm{GL}(V)$ be finite, and let
$L\triangleleft G$ be quasisimple such that $V|_L$ is irreducible
and admits a real model.  Put $d=\dim_{\mathbf C}V$, assume
$\Q(i)\subseteq\Q(\chi_V)$, and suppose that the
conjugate-generation parameter for every nonidentity automorphism
of $L/Z(L)$ induced by $G$ is at most $a$.
For a sphere-cover source with compact multiplicity eight and
$b$ genuine coefficient branches,
\[
 2d+8\geq2\lceil d/2\rceil+(b-2)d/a
       \geq d+(b-2)d/a.
\]
In particular, $a\leq10$ and $d\geq34$ exclude a
sixteen-dimensional period image.
\end{lemma}

\begin{proof}
Work in a real model of $L$ and average a real positive form
$Q$ over $L$.  The positive Hermitian form obtained by averaging
over $G$ is a positive scalar multiple of $Q$, by irreducibility.
Thus $G$ preserves $Q$ as a Hermitian form.  For $g\in G$,
the real intertwining equations for its induced automorphism of
$L$ have a one-dimensional complex solution space, spanned by
$g$.  They therefore have a nonzero real solution $A$, which
is invertible, and $g=cA$.  The identity $g^*Qg=Q$ gives
$A^{\mathsf T}QA=|c|^{-2}Q$.  Hence
\[
 g=\lambda R,\qquad |\lambda|=1,
 \qquad R\in\mathrm O(Q,\mathbf R).
\]
The scalar class in $\mathbf C^*/\mathbf R^*$ is well defined
and multiplicative.  It is nontrivial on $G$, since otherwise
all character values would be real, contradicting the Gaussian
subfield.  A generating product-one branch tuple therefore has
at least two entries with nonreal scalar phase.

For such an entry $g=\lambda R$, its fixed space is the
$\lambda^{-1}$-eigenspace of the real matrix $R$.  Complex
conjugation supplies a distinct eigenspace of the same dimension,
so its moving rank is at least $\lceil d/2\rceil$.
Every other genuine entry has moving rank at least $d/a$ by
Lemma~\ref{lem-conjugate-generation-support}; its proof includes
all scalar and central-cover possibilities.  Summing and using
the compact Euler identity proves the inequalities.
If the period image has dimension sixteen, then $b\geq19$;
for $a\leq10$ the inequalities imply $d\leq80/7$, a
contradiction to $d\geq34$.
\end{proof}

\subsection{Characteristic-zero rows and the Gaussian degree bound}
\begin{proposition}\label{prop-quasisimple-small-degrees}
Let $26\le d\le77$. Assume the character field of the irreducible coefficient $V$ contains $\Q(i)$, and the faithful coefficient group contains a normal quasisimple group $L$ acting irreducibly. Then its compact multiplicity-eight period image has dimension at most fifteen.
\end{proposition}
\begin{proof}
A counterexample must have sphere base, at least nineteen genuine branches, and sum of moving ranks $2d+8$. Write $S=L/Z(L)$ and let $a$ bound the number of conjugates of every nonidentity induced automorphism required to generate a group containing $S$. Lemma~\ref{lem-conjugate-generation-support} shows that $a\le8$ is impossible since $19d/8>2d+8$ for $d\ge26$. We detail the finite list, since the characteristic restriction and the spin rows matter.

The generic entries in Hiss--Malle \cite[Theorem~1 and Table~2, pp.~22 and 31]{HissMalle} are $\mathrm{PSL}_2(q)$ and its central covers with $a\le5$ by \cite[Lemma~3.1]{GS}, or the ordinary deleted permutation module for $A_{d+1}$. In the latter case every automorphism is induced by a permutation, because $d+1\ge27$, and the centralizer is scalar by irreducibility. Theorem~\ref{thm-scalar-standard-all-ranks} applies.

For the other entries use the \emph{complete corrected} Table~2 of \cite[pp.~102--110]{HissMalleCorrection}. An explicit zero or an excluded list of positive characteristics in its characteristic column admits characteristic zero. A positive-characteristic list without zero does not. Here are all the simple quotients in the selected rows, in the notation of that table, grouped by the published conjugate-generation bounds.
\[
\begin{array}{l|l}
\text{family}&\text{simple quotients occurring, with field size in parentheses}\\ \hline
 A&A_7,A_8,A_9,A_{10},A_{11},A_{12},A_{13},A_{14},A_{15}\\
 L&L_3(3,4,5,7,8),\ L_4(3),\ L_5(2),\ L_6(2)\\
 U&U_3(3,4,5,7,8,9),\ U_4(2,3,4),\ U_5(2,3),\ U_6(2),\ U_7(2)\\
 S&S_4(4,5,9,11),\ S_6(2,5),\ S_8(2,3)\\
 O&O_7(3),\ O_8^{\pm}(2)\\
 \text{exceptional}&{}^2F_4(2)',\ {}^3D_4(2),\ F_4(2),\ G_2(3,4),\ {}^2B_2(8)\\
 \text{sporadic}&M_{11},M_{12},M_{22},M_{23},M_{24},J_1,J_2,\mathrm{HS},\mathrm{He},\mathrm{Ru},\mathrm{Suz}.
\end{array}
\]
Here $L_3(3,4,5,7,8)$, for example, denotes five distinct groups. The union includes all ordinary central-cover rows through their simple quotients, including $2.F_4(2)$ at degree $52$. At degree $49$ every nongeneric row is modular. The sporadic groups have $a\le8$ from \cite[Table~1, p.~554]{GS}. The exceptional groups have $a\le8$ from \cite[Theorem~5.1; Propositions~5.5, 5.7, 5.8]{GS}, including the $F_4$ exception. Lemmas~3.1--3.4 and Theorems~4.1--4.4 there give $a\le8$ on the displayed classical rows except $S_8(2)$, which has $a\le9$; this includes the transvection exceptions, graph automorphisms and triality. Lemma~6.1 there gives $a\le n-1$ for $A_n$, and $a\le n/2$ for nontranspositions with $n>6$. Bounds proved first for prime-order elements extend to every nonidentity automorphism: the subgroup generated by corresponding conjugates contains the one generated by conjugates of a nonidentity prime-order power.

For transparency the entire list that survives $a\le8$ is displayed below. Parenthesized signs are Frobenius--Schur indicators of ordinary representations, with $0$ denoting non-self-dual. Every degree in a row has the indicated sign.
\[
\begin{array}{c|l|c|c}
 L&d&\text{indicator}&a\text{ at most}\\ \hline
 A_{10}&35,36,42,75&+1&9\\
 2.A_{10}&48&0&9\\
 2.A_{10}&64&+1&9\\
 A_{11}&44,45&+1&10\\
 A_{12}&54,55&+1&11\\
 A_{13}&65,66&+1&12\\
 A_{14}&77&+1&13\\
 2.A_{12},\ 2.A_{13}&32&-1&12\\
 2.A_{14}&64&-1&13\\
 2.A_{15}&64&0&14\\
 S_8(2)&35,51&+1&9.
\end{array}
\]
The $+1$ rows admit real models. Lemma~\ref{lem-real-model-phase} requires $2d+8\ge d+17d/a$. This is impossible for every such row: even at $a=13$ and $d=77$ one has $17d/a-d>8$, and substitution at the least degree for each of $a=9,10,11,12$ gives the same strict inequality. The degree-$48$ row requires $19\lceil48/9\rceil=114>104$.

It remains to treat $2.A_n$ for $n=12,13,14,15$. If the induced automorphism is not a transposition, $a\le n/2$ by \cite[Lemma~6.1]{GS}, so its moving rank is at least $d/8$. If it is a transposition, consider a Schur cover of $S_n$ and lifts $s,t$ of $(12),(34)$. For its central involution $z$ the relation is $st=zts$ \cite[\S4.1]{FayersMorotti}. Thus $u=st$ lies in $2.A_n$ and $sus^{-1}=zu$. An automorphism of the perfect group $2.A_n$ acting trivially on $A_n$ is trivial, since its central discrepancy is a homomorphism. After conjugating the transposition, the inertia element $g$ induces the same automorphism of $2.A_n$ as $s$. The faithful representation has $z=-I$, so $u^{-1}gu=-g$ and $\operatorname{tr}(g)=0$. For finite order this implies $\operatorname{rank}(g-I)\ge d/2$, by summing $1-\operatorname{Re}\lambda$ over its eigenvalues. This argument also covers scalar multiples and does not require an extension of the representation to $2.S_n$. Scalar inertia moves $d$ dimensions. In these spin cases $19d/8>2d+8$ as before. This exhausts the table.
\end{proof}

\subsection{A uniform Gaussian coefficient-rank bound}

The preceding restrictions can now be assembled using a published
structure theorem for primitive finite linear groups.  This step
does not assume that a chosen normal subgroup acts irreducibly;
that condition is supplied by the structure theorem after the
ordered tensor case has been excluded.

\begin{theorem}\label{thm-gaussian-cover-rank}
Let $V$ be a nontrivial irreducible complex coefficient
representation of a finite group, with
$\Q(i)\subseteq\Q(\chi_V)$.  Suppose that a finite-cover
family has compact $V$-multiplicity of dimension eight, Hodge
numbers $(4,4)$, and period image of dimension sixteen.  Then
\[
                         \dim_{\mathbf C}V\geq78.
\]
\end{theorem}

\begin{proof}
Suppose that a source contradicts the conclusion, and choose one
of least coefficient dimension $d<78$ among all sources satisfying
the hypotheses. Pass to the faithful coefficient image $G$ and
fill in points with identity coefficient inertia. The reflection
theorem and Theorem~\ref{thm-finite-cover-rank} give $d\geq26$.
If $V$ were imprimitive, write it as $\operatorname{Ind}_H^G U$
from a block stabilizer. The block representation $U$ is irreducible;
it is nontrivial because induction of the trivial representation
contains constants. Compact Shapiro identifies the full multiplicity
Hodge variation, retaining dimension eight, Hodge numbers $(4,4)$
and period-image dimension sixteen. Equation
\eqref{eq-induced-character-field-inclusion} puts $\Q(i)$ in
$\Q(\chi_U)$. Passing to the faithful image of $U$ therefore
gives another source satisfying the theorem's hypotheses, of
strictly smaller coefficient dimension. This contradicts the
choice of $d$. Thus $G$ is primitive.
The positive-genus bound shows that the coefficient base is a
sphere. Theorem~\ref{thm-ordered-small-factors78} excludes every
ordered tensor decomposition, since such a source would have
degree at least seventy-eight.

We use \cite[Lemma~6.3, p.~375]{ZalesskiEigenvalues}.
For a finite irreducible primitive complex group with no ordered
tensor decomposition, that lemma supplies one of the following:
\begin{enumerate}
 \item an irreducibly acting normal subgroup $N$ that is a
 central product of quasisimple groups permuted transitively
 by $G$;
 \item an irreducibly acting normal $p$-subgroup $E$ such that
 $EZ(G)/Z(G)$ is elementary abelian.
\end{enumerate}
The convention is the ordered tensor convention: the paragraph
following Lemma~6.8 on p.~376 of the same source defines tensor
decomposability by containment in
$\mathrm{GL}(V_1)\otimes\mathrm{GL}(V_2)$.
In particular the cited lemma includes the possibility of
permuted tensor factors.

In the second case,
$[E,E]\subseteq E\cap Z(G)\subseteq Z(E)$.
Proposition~\ref{prop-extraspecial-cover-obstruction}, in its
class-two form, applies and contradicts dimension sixteen.
This does not require a chosen extraspecial subgroup of $E$ to
be normal in $G$.

In the first case write $N=L_1\cdots L_t$ as the indicated
central product.  Pulling the irreducible representation back to
$L_1\times\cdots\times L_t$ gives
\[
 V\simeq U_1\otimes\cdots\otimes U_t,
\]
where $U_j$ is irreducible for $L_j$.  Every $U_j$ has dimension
at least two: the coefficient image is faithful and a quasisimple
group has no nontrivial one-dimensional representation.
Transitivity on the factors gives a common dimension $a$.
Moreover, $G$ preserves this tensor structure up to permutation.
Indeed, after permuting the factors according to conjugation,
the action on each factor can be implemented by an intertwiner;
the quotient of the resulting tensor map and the given element
centralizes the irreducibly acting $N$, and is scalar by Schur's
lemma.

If $t\geq2$, Proposition~\ref{prop-permuted-tensor100}
would require $d\geq100$, a contradiction. If $t=1$, $N$ is normal quasisimple acting irreducibly and Proposition~\ref{prop-quasisimple-small-degrees} excludes every remaining $26\le d\le77$. This contradicts the choice of a least counterexample, proving $d\ge78$.
\end{proof}

The theorem is a necessary condition on finite-cover
constructions.  It neither gives a generating branch tuple nor
constructs a dominant Gaussian family or an algebraic Weil
detector.

\begin{corollary}\label{cor-gaussian-cover-rank}
Every irreducible complex inducing block for a dominant source as in the theorem has dimension at least $78$. An imprimitive coefficient has dimension at least $156$. Every such coefficient preserving an ordered nontrivial tensor decomposition has dimension at least $100$.
\end{corollary}
\begin{proof}
Apply the theorem to the variation on the intermediate curve, whose precise identifying isomorphism and character-field inclusion were proved in Corollary~\ref{cor-inducing-threshold}. A proper block system has at least two blocks. In the primitive ordered case apply Proposition~\ref{prop-primitive-ordered100}; in the imprimitive case the preceding lower bound suffices.
\end{proof}

\section{An exact obstruction-space criterion for a pure Weil character}
\label{sec-pure-weil-complexes}
This section turns strong semiregularity for a pure Weil character into an exact dimension test.

Let $A$ have dimension $g=2n\ge4$, let $K$ act with signature $(n,n)$, and write $W_K\subset H^{2n}(A,\Q)$ for its Weil plane. For a perfect complex $E$, its Hochschild semiregularity map is
\[
 \sigma_E^2:\operatorname{Ext}^2(E,E)\longrightarrow HH_{-2}(A).
\]
If a finite group $G\subset A\times A^\vee$ acts coherently by translations and tensor products with degree-zero line bundles, and $E$ is $G$-equivariant, call $E$ \emph{strongly $G$-semiregular} when this map is injective on the invariant self-Ext space. The coherence and the equivariant structure are part of the hypothesis. A finite group of other automorphisms is not covered by this definition here.

\begin{theorem}[The exact dimension test]\label{thm-pure-weil-ext}
Suppose that $B\in H^{1,1}(A)\cap H^2(A,\Q)$ and
\[
 e^B\operatorname{ch}(E)=w\in W_K\setminus\{0\}.
\]
Then, for the preceding action and equivariant structure,
\[
 E\text{ is strongly }G\text{-semiregular}
 \quad\Longleftrightarrow\quad
 \dim_{\C}\operatorname{Ext}^2(E,E)^G
     =2\binom{2n}{2}=2n(2n-1).
\]
The assertion includes the trivial group. Every such equivariant object has invariant second self-Ext dimension at least $2n(2n-1)$. Neither simplicity nor vanishing of negative self-Ext is needed for this equivalence. The latter vanishing is a separate hypothesis for the deformation theorem.
\end{theorem}

\begin{proof}
Put $T=H^0(A,T_A)$, $U_0=H^1(A,\mathcal O_A)$ and $H=U_0\oplus T$. The tangent bundle is trivial and the Todd class is one. Multiplicative Hochschild--Kostant--Rosenberg identifies
\[
 HH^*(A)=\bigwedge^*H,\qquad \dim H=2g,
\]
where $(\alpha,\xi)$ acts on Hodge cohomology by $\alpha\wedge-+\iota_\xi$. The characteristic maps
\[
 \operatorname{ev}_E^j:HH^j(A)\longrightarrow\operatorname{Ext}^j(E,E)
\]
form a graded algebra homomorphism, and the trace identity gives
\begin{equation}\label{eq-pure-weil-trace}
 \sigma_E^j\operatorname{ev}_E^j(x)=x\cdot\operatorname{ch}(E).
\end{equation}
We use the full Hochschild action, including the bivector and gerbe summands; the relevant Atiyah--Chern identities are \cite[Proposition~6.2.1, Corollary~6.3.2 and Theorem~6.4.2]{BFHH}.

Choose a nonzero holomorphic volume form. Cap product with it identifies $HH^j(A)$ with $HH_{g-j}(A)$, so the character corresponds to an element of $\bigwedge^gH$. Serre duality pairs $\operatorname{Ext}^2(E,E)$ perfectly with $\operatorname{Ext}^{g-2}(E,E)$. Under this pairing and the Hochschild trace pairing, $\sigma_E^2$ is adjoint to $\operatorname{ev}_E^{g-2}$. Indeed pairing the categorical trace of an endomorphism $u$ with a Hochschild operation $x$ is the Serre trace of $u\operatorname{ev}_E(x)$. The categorical adjunction is \cite[Proposition~11, p.~83; \S7.3, pp.~88--89]{CaldararuWillerton}. Equivalently, the same identity follows term by term from the expression $\operatorname{tr}(u\operatorname{At}(E)^j/j!)$.

Translations and degree-zero tensor products act trivially on Hochschild cohomology and preserve the volume and Serre trace. Evaluation therefore lands in invariant self-Ext. Averaging a dual vector shows that Serre duality restricts to a perfect pairing on invariants. If $R^j=\operatorname{Ext}^j(E,E)^G$, the adjunction becomes
\begin{equation}\label{eq-pure-weil-dual}
 \sigma_E^2|_{R^2}\text{ injective}
 \quad\Longleftrightarrow\quad
 HH^{g-2}(A)\longrightarrow R^{g-2}\text{ surjective}.
\end{equation}

The rational $B$-field is handled without choosing a line bundle representing it. Define the invertible shear
\[
 T_B(\alpha,\xi)=(\alpha+\iota_\xi B,\xi).
\]
The type $(1,1)$ of $B$ places the first component in $U_0$. Directly,
\[
 x\cdot(e^Bz)=e^B(T_Bx\cdot z).
\]
Thus $\operatorname{ev}_{E,B}=\operatorname{ev}_E\circ\bigwedge T_B$ is still an algebra homomorphism, $\sigma_{E,B}=e^B\sigma_E$ has the same injectivity, and their composite is cap product with $w$. Surjectivity in \eqref{eq-pure-weil-dual} is unchanged by this shear.

Write $H^{1,0}(A)=X\oplus Y$ for the two $K$-eigenspaces, each of dimension $n$. Then
\[
 H^1_\sigma=X\oplus\overline Y,
 \qquad H^1_{\bar\sigma}=Y\oplus\overline X.
\]
The rational nonzero class $w$ has nonzero coefficients on both conjugate determinant lines. Under the volume identification it becomes
\[
 \eta=a\operatorname{vol}_{H_1}+b\operatorname{vol}_{H_2},
 \quad ab\ne0,\qquad
 H_1=Y^*\oplus\overline Y,\quad H_2=X^*\oplus\overline X.
\]
Here $H=H_1\oplus H_2$ and $\dim H_i=g$. Multiplication by $\eta$ on $\bigwedge^2H$ has kernel exactly $H_1\otimes H_2$ and rank $2\binom g2$. The mixed products kill both top forms. The pure second exterior powers multiply injectively by the opposite top form, with distinct bidegrees since $g\ge4$.

The composite in \eqref{eq-pure-weil-trace}, after the shear, consequently has rank $2\binom g2$. This proves the lower bound on $\dim R^2$ and proves sufficiency when equality holds.

For necessity suppose that the semiregularity map on $R^2$ is injective. Every element of its quadratic annihilator $H_1\otimes H_2$ evaluates to zero, by \eqref{eq-pure-weil-trace}. Evaluation is an algebra homomorphism, so it kills the exterior ideal generated by these mixed products. Its degree-$g-2$ image is therefore a quotient of
\[
 \bigwedge^{g-2}H_1\oplus\bigwedge^{g-2}H_2,
\]
of dimension $2\binom g2$. Equation~\eqref{eq-pure-weil-dual} says that this image is all of $R^{g-2}$. Invariant Serre duality gives $\dim R^2=\dim R^{g-2}\le2\binom g2$, and the reverse inequality was already proved. This proves necessity and the theorem.
\end{proof}

Strong semiregularity implies the weak equivariant condition in Perry's theorem: the forgetful semiregularity square commutes, so an element killed by the equivariant trace is also killed by the injective ordinary trace on invariants. No general equality of the weak and strong definitions is needed here. For a pure Weil character on an eightfold, the exact strong criterion is $\dim\operatorname{Ext}^2(E,E)^G=56$.

Bhattacharjee and Bhattacharya \cite[Theorems~10 and 39]{BBSec} exclude the equality in the nonequivariant setting for an exactly pure character, using deformations to nonprojective tori. Their proof of deformation effectivity for complexes with negative self-extensions is a further analytic input. The dimension equality of Theorem~\ref{thm-pure-weil-ext} is pointwise and applies to the ordinary trace restricted to invariants. Perry's equivariant semiregularity trace has its target in the Hochschild homology of the invariant category \cite[Definition~2.6 and Theorem~1.2]{Perry}.
\section{A Gaussian character and its gluing obstruction}\label{sec-gaussian-character}
We apply Theorem~\ref{thm-pure-weil-ext} to an explicit character and all its indicated two-level gluings.
\subsection{An integral character on the principal Gaussian family}

Let $(X,h)$ be a principally polarized abelian fourfold and set $A=X\times X$. The endomorphism $\rho(x,y)=(-y,x)$ gives a Gaussian action of signature $(4,4)$ preserving the product polarization $\theta$. With respect to a symplectic basis of $H^1(X,\Z)$, the Gaussian Hermitian lattice has four blocks $\left(\begin{smallmatrix}0&i\\-i&0\end{smallmatrix}\right)$. Multiplication of a basis vector in each block by a unit gives the hyperbolic plane. Thus this point belongs to the principal family $U^4$.

Let $m$ be addition and put
\[
 S=p_1^*h-p_2^*h,\qquad
 \ell=m^*h-p_1^*h-p_2^*h,\qquad
 \Omega=(S+i\ell)/2.
\]
For $a=x+iy\in\Z[i]$ put $D(a)=xS-y\ell=a\Omega+\bar a\bar\Omega$, an integral divisor class. Choose its line bundle multiplicatively in $a$. If $u_1,\ldots,u_8$ is a symplectic basis on the first factor and $v_1,\ldots,v_8$ the corresponding basis on the second, then $\zeta_j=u_j+iv_j$ is an $i$-eigenvector and
\[
 \Omega=\frac12\sum_{j=1}^4\zeta_{2j-1}\zeta_{2j}.
\]
It is nondegenerate on the eight-dimensional eigenspace, with $\Omega^5=0$ and $\bar\Omega^5=0$.

The Hermitian matrix of $D(a)$, relative to the product polarization, is
\[
 \begin{pmatrix}x&-y\\-y&-x\end{pmatrix}\otimes I_4.
\]
For $a\ne0$ its eigenvalues are $|a|$ and $-|a|$, each four times. The index theorem for line bundles gives cohomology only in degree four, unchanged by a degree-zero twist, with dimension $\Nm(a)^4$. This instance can also be seen by an isogeny: rational congruence diagonalizes the indicated nonsingular rational symmetric matrix to one positive and one negative rational entry. After clearing denominators the corresponding isogeny pulls the line bundle back to an exterior product of an ample bundle on $X$ and an antiample bundle on $X$, up to a degree-zero twist. Kodaira vanishing, Serre duality and K\"unneth give concentration in degree four. Pullback by a finite \'etale isogeny contains the original cohomology as a direct summand, so the same concentration holds before pullback. Riemann--Roch gives the stated dimension.

\begin{proposition}[A pure sixteen-term character]\label{prop-sixteen-line-character}
Fix $M\ge2$ and set
\[
 (c_1,c_2,c_3,c_4)=(1,i,M(1+i),M(1-i)),
 \quad a_J=\sum_{j\in J}c_j,\quad L_J=L_{D(a_J)}.
\]
The sixteen classes $D(a_J)$ are distinct. For
\[
 \xi=\sum_{J\subset\{1,2,3,4\}}(-1)^{|J|}[L_J],
 \qquad B=-\frac12D(c_1+c_2+c_3+c_4),
\]
one has the exact identity
\[
 e^B\operatorname{ch}(\xi)
   =w=2iM^2(\Omega^4-\bar\Omega^4)\ne0.
\]
This is a rational Weil class, with no other Chern-character components.
\end{proposition}

\begin{proof}
Equality of two subset sums would give
\[
 \epsilon_1+M(\epsilon_3+\epsilon_4)=0,
 \qquad \epsilon_2+M(\epsilon_3-\epsilon_4)=0,
 \qquad \epsilon_j\in\{-1,0,1\}.
\]
Since $M\ge2$, both parenthesized integers and then all $\epsilon_j$ vanish. The divisor map is injective, proving distinctness.

The alternating exponential is
\[
 e^B\operatorname{ch}(\xi)
 =\prod_{j=1}^4 2\sinh(D(c_j)/2).
\]
Its arguments are $S,-\ell,M(S-\ell),M(S+\ell)$, so its degree-four component is
\[
 -M^2S\ell(S^2-\ell^2)=2iM^2(\Omega^4-\bar\Omega^4).
\]
Only codimensions four, six and eight can occur. The codimension-six term is $w\sum_jD(c_j)^2/24$. But
\[
 \sum_jD(c_j)^2=(1+2M^2)(S^2+\ell^2)
   =4(1+2M^2)\Omega\bar\Omega,
\]
whose product with $w$ vanishes. Finally $(x,y)\mapsto(x,-y)$ fixes $S$ and negates $\ell$. It negates the whole hyperbolic-sine product, while acting as $+1$ on top cohomology. Its codimension-eight term is therefore zero.

The two fourth powers span the conjugate Weil lines. They are independent, so $w\ne0$; its displayed expression as a product of integral divisors proves rationality. More precisely, if $w_1=\operatorname{Im}(\zeta_1\cdots\zeta_8)$, then $\Omega^4=(3/2)\zeta_1\cdots\zeta_8$ and $w=-6M^2w_1$. With the product principal orientation,
\[
 \int_A w_1^2=128,\qquad \int_Aw^2=4608M^4.
\]
Indeed the product of the two conjugate volume elements integrates to $256$, while their individual squares vanish. Also $\theta w=0$, since each summand of $\theta$ contains one factor from each Gaussian eigenspace.
\end{proof}

\subsection{Every two-level gluing has the same excessive obstruction space}

The next proposition rules out the whole extension family, including its simple members. Put
\[
 P=\bigoplus_{|J|\text{ even}}L_J,
 \qquad Q=\bigoplus_{|J|\text{ odd}}L_J.
\]

\begin{proposition}\label{prop-sixteen-line-gluing}
For every $\delta\in\operatorname{Ext}^4(P,Q)$, let $E_\delta$ be defined by the triangle
\[
 Q[3]\longrightarrow E_\delta\longrightarrow P
       \xrightarrow{\delta}Q[4].
\]
Then $E_\delta$ has no negative self-Ext and has normalized character $w$ from Proposition~\ref{prop-sixteen-line-character}. It satisfies
\[
 \operatorname{Ext}^2(E_\delta,E_\delta)
       \simeq H^2(A,\mathcal O_A)^{\oplus16},
 \qquad\dim\operatorname{Ext}^2(E_\delta,E_\delta)=448.
\]
Every finite translation and degree-zero-tensor action for which it is equivariant fixes this entire space. Consequently none of these complexes is strongly equivariantly semiregular. If all sixty-four components of $\delta$ are nonzero, the complex is simple nevertheless.
\end{proposition}

\begin{proof}
The triangle is a cone construction and has precisely two cohomology sheaves, $H^0(E_\delta)=P$ and $H^{-3}(E_\delta)=Q$. Its $K$-class is $[P]-[Q]=\xi$. Distinct line bundles in the construction have differences of index four, so
\[
 \operatorname{Ext}^k(L_J,L_{J'})=0\quad(J\ne J',\ k\ne4),
 \qquad\operatorname{Ext}^k(L_J,L_J)=H^k(A,\mathcal O_A).
\]
Use the self-hyper-Ext spectral sequence
\[
 E_2^{p,q}=\bigoplus_i
 \operatorname{Ext}^p(H^i(E_\delta),H^{i+q}(E_\delta))
 \ \Longrightarrow\ \operatorname{Ext}^{p+q}(E_\delta,E_\delta).
\]
Its only rows are $q=0,\pm3$. Each off-diagonal row is supported at $p=4$. Thus there are no terms of negative total degree, proving gluability. In total degree two the sole term is
\[
 E_2^{2,0}=\operatorname{Ext}^2(P,P)\oplus\operatorname{Ext}^2(Q,Q)
       =H^2(A,\mathcal O_A)^{\oplus16}.
\]
The only possible outgoing differential is $d_4$ to $\operatorname{Ext}^6(P,Q)=0$; the only possible incoming differential starts at $\operatorname{Ext}^{-2}(Q,P)=0$. There are no other rows that can reach or leave this term. The edge map is the asserted isomorphism. Its dimension is $16\binom82=448$.

In degree zero, the $d_4$ differential from diagonal scalar endomorphisms sends the scalar at one endpoint of a component of $\delta$ minus the scalar at its other endpoint to that multiple of the component. If all components are nonzero, the complete bipartite graph is connected and forces all sixteen scalars to agree. There is no other term in total degree zero, proving simplicity.

An equivariant translation--tensor functor preserves cohomology and first Chern classes. Distinctness of the sixteen classes therefore prevents it from permuting their line summands. On each $\operatorname{Ext}^2(L_J,L_J)=H^2(\mathcal O_A)$, translation acts trivially and the scalar ambiguity of the identification acts trivially by conjugation. The edge isomorphism is equivariant, so every one of the $448$ classes is invariant. Theorem~\ref{thm-pure-weil-ext} now excludes strong semiregularity.
\end{proof}

\section{An obstruction for arbitrary complexes on the graph supports}
\label{sec-localized-support}
The trace of multiplication by a normal coordinate detects an obstruction for an entire complex, including its nilpotent structure along its support.

\begin{theorem}\label{thm-localized-support}
Let $Z_1,\ldots,Z_r$ be translates of abelian subvarieties of the same codimension $c$ in a complex abelian variety $A$. Suppose every pairwise intersection has codimension at least two in each component. Let $E$ be a perfect complex whose cohomology sheaves are supported on $\bigcup_iZ_i$. Write
\[
 m_i(E)=\sum_j(-1)^j
 \operatorname{length}_{\mathcal O_{A,\eta_i}}
 \mathcal H^j(E)_{\eta_i}
\]
for its generic virtual multiplicity at $Z_i$. For a first-order deformation $\kappa\in H^1(A,T_A)$, let $\nu_i(\kappa)\in H^1(Z_i,N_{Z_i/A})$ be its normal restriction. If $m_i(E)\ne0$ and $\nu_i(\kappa)\ne0$ for some $i$, then $E$ has no perfect deformation in direction $\kappa$, even with an arbitrary infinitesimal gerbe twist.
\end{theorem}

\begin{proof}
Remove the pairwise intersections and then the other components. On the resulting open neighborhood of $Z_i^\circ$, the complex is supported on $Z_i^\circ$ alone. Since the removed subset has codimension at least two in the smooth variety $Z_i$, its local cohomology in degrees zero and one with coefficients in a locally free sheaf vanishes. The localization sequence gives an injection
\[
 H^1(Z_i,N_{Z_i/A})\lhook\joinrel\longrightarrow
 H^1(Z_i^\circ,N_{Z_i/A}|_{Z_i^\circ}).
\]
For finite intersections in a four-dimensional graph this is an isomorphism; only injectivity is needed.

Translate $Z_i$ to the origin and write $A=V/\Lambda$ and
$Z_i=W/\Lambda_i$, where $\Lambda_i=\Lambda\cap W$. Choose a complex
vector-space complement $N$ to $W$. A first-order deformation of a complex
torus is a first-order change of its periods. On a lifted coordinate cover
near $Z_i$, its transition maps can therefore be written
\[
 x_b=x_a+\lambda_{ab}+\epsilon a_{ab},\qquad
 z_b=z_a+\epsilon b_{ab},\qquad \epsilon^2=0.
\]
Here $x$ is tangential, $z$ is normal, $\lambda_{ab}\in\Lambda_i$, and
$a_{ab},b_{ab}$ are constant on each connected overlap. The cocycle
$(b_{ab})$ represents $\nu_i(\kappa)$. The tangential transitions are
independent of $z$ and define a first-order deformation of $Z_i$.
These coordinates may be taken on formal neighborhoods: the lattice of
the quotient torus is discrete, so only $\Lambda_i$ identifies points in
the completion along $Z_i$.

Suppose that a perfect lift $\widetilde E$ exists, allowing an arbitrary
gerbe whose central restriction is trivial. Trivialize the gerbe on the
coordinate charts and push the resulting complexes along the local
projection to the tangential chart. Denote the pushed complexes by $F_a$.
They are perfect. Indeed their cohomology is finite over the tangential
ring, because the normal ideal acts nilpotently on the central
cohomology and $\epsilon$ is nilpotent. A bounded complex of finite free
modules over the ambient formal power-series ring has finite Tor
amplitude over the tangential ring, since that power-series ring is flat.
Finite coherent cohomology and finite Tor amplitude imply perfection.
This argument permits arbitrary cohomology and does not require a flat
sheaf representative of $\widetilde E$.

The virtual rank of $F_a$ is $m=m_i(E)$. At the generic point of the
central tangential chart this is precisely the alternating length in the
statement, after forgetting the nilpotent normal-coordinate action.
For each normal coordinate take the categorical trace
\[
 t_a^\alpha=\operatorname{Tr}_{F_a}(z_a^\alpha).
\]
Modulo $\epsilon$ this trace is zero: over the generic point,
$z_a^\alpha$ acts nilpotently on every finite-dimensional cohomology
space, and its alternating trace vanishes. A holomorphic function on the
reduced chart vanishing generically vanishes identically. Thus
$t_a^\alpha=\epsilon f_a^\alpha$ for a holomorphic function
$f_a^\alpha$ on the central chart.

On an overlap, invariance of categorical trace under conjugation gives
\[
 t_b^\alpha-t_a^\alpha
   =\epsilon b_{ab}^\alpha\operatorname{Tr}_{F_a}(\operatorname{id})
   =\epsilon m b_{ab}^\alpha.
\]
The scalar gerbe factor on a triple overlap cancels under conjugation.
The tangential first-order translation changes $\epsilon f_a^\alpha$
only to order $\epsilon^2$. It follows that
$f_b^\alpha-f_a^\alpha=m b_{ab}^\alpha$. Hence
$m\nu_i(\kappa)|_{Z_i^\circ}=0$. The injection already proved and $m\ne0$
contradict the hypothesis.

The usual first-order obstruction theorem identifies this
nonexistence with the nonvanishing of
$\kappa\mathbin{\lrcorner}\operatorname{At}(E)+\beta\operatorname{id}_E$
for every $\beta$; see \cite[Corollary~3.4]{HT}. The scalar term is also
seen directly in the twisted \v Cech lifting equations. No simplicity
or vanishing of negative self-extensions is needed for this square-zero
obstruction.
\end{proof}

The local trace used here is consistent with the localized
semiregularity construction of Buchweitz--Flenner
\cite[Remark~4.7(2), p.~170; Proposition~8.2 and formula~(3),
pp.~200--201]{BF}. The generic multiplicity is the alternating length
specified in the theorem, not the virtual rank of the derived
restriction to the support, which has normal-Tor cancellation.

\subsection{Arbitrary proper abelian support directions}

The normal obstruction is not confined to scalar graphs.  The following
linear-algebra fact concerns the full polarized Weil deformation space
at any point, including a decomposed point.  It requires neither a
principal polarization nor stability of the support under the
imaginary quadratic field.

\begin{lemma}[A proper abelian subvariety has a nonzero Weil normal direction]
\label{lem-proper-abelian-weil-normal}
Let $(A,\lambda,K)$ be a polarized abelian variety of Weil type of
dimension $2n$, with $n\geq2$, and let $\mathcal D$ be its full local
polarized $K$-linear deformation space.  For every connected abelian
subvariety $B\subset A$ with $0<\dim B<2n$, the normal restriction
\[
 \nu_B:T_{[A]}\mathcal D\longrightarrow H^1(B,N_{B/A})
\]
of the Kodaira--Spencer map is nonzero.  The same holds for a translate
of $B$.  In particular, $B$ need not be $K$-stable.
\end{lemma}

\begin{proof}
Put $V_{\mathbf R}=H_1(A,\mathbf R)$, and let $J$ be the complex
structure defining $A$.  The fixed $K$-action makes $V_{\mathbf R}$
a complex vector space of dimension $2n$ independently of $J$.
The polarization gives a Hermitian form of signature $(n,n)$.
The space $\mathcal D$ is locally the domain of positive complex
structures commuting with $K$, namely
\[
 U(n,n)/(U(n)\times U(n));
\]
see \cite[\S4.5, p.~7]{vGWeilSpinor}.  Choose a basis for this
fixed $K\otimes_{\mathbf Q}\mathbf R$-complex structure in which
the Hermitian form and $J$ have matrices
\[
 H=\begin{pmatrix}I_n&0\\0&-I_n\end{pmatrix},
 \qquad
 J=\begin{pmatrix}iI_n&0\\0&-iI_n\end{pmatrix},
\]
after reversing a sign convention if necessary.  The real tangent
directions of the domain are represented by
\[
 \mathfrak p=
 \left\{X_C=\begin{pmatrix}0&C\\C^*&0\end{pmatrix}:
                 C\in M_n(\mathbf C)\right\}.
\]
They satisfy $X_CJ=-JX_C$.  The corresponding path of complex
structures is $J(t)=e^{tX_C}Je^{-tX_C}$, so
\[
 \dot J(0)=[X_C,J]=2X_CJ.
\]

Let $U_{\mathbf R}=H_1(B,\mathbf R)\subset V_{\mathbf R}$.
It is $J$-stable.  In the decomposition of $V_{\mathbf C}$ for $J$,
a Kodaira--Spencer class is a linear map
$\kappa:V^{0,1}\to V^{1,0}$.  Its normal restriction is the
induced map
\[
 U^{0,1}\longrightarrow V^{1,0}/U^{1,0}.
\]
This is the usual identification
$H^1(B,N_{B/A})=\operatorname{Hom}_{\mathbf C}
(U^{0,1},V^{1,0}/U^{1,0})$, since the tangent and normal bundles
of an abelian subvariety are trivial.

Suppose $\nu_B$ were zero on all of $T_{[A]}\mathcal D$.
The preceding map would vanish for every holomorphic tangent
direction.  Its complex conjugate vanishes as well, because
$U_{\mathbf R}$ is real.  Thus every real first variation of $J$
preserves $U_{\mathbf R}$.  The displayed identity, together with
$JU_{\mathbf R}=U_{\mathbf R}$, shows that
\[
 X_CU_{\mathbf R}\subset U_{\mathbf R}\qquad(C\in M_n(\mathbf C)).
\]
Consequently $U_{\mathbf R}$ is invariant under the real Lie algebra
generated by $\mathfrak p$.

That Lie algebra is $\mathfrak{su}(n,n)$.  Here is a direct check.
After complexification, the combinations $X_C\mp iX_{iC}$ give
the two independent off-diagonal block spaces
\[
 \begin{pmatrix}0&C\\0&0\end{pmatrix},\qquad
 \begin{pmatrix}0&0\\D&0\end{pmatrix}.
\]
Commutators of their elementary matrices give all off-diagonal
matrices in the two diagonal blocks and all traceless diagonal
matrices.  They therefore generate $\mathfrak{sl}_{2n}(\mathbf C)$.
Since $\mathfrak p\subset\mathfrak{su}(n,n)$, the real generated
algebra is exactly $\mathfrak{su}(n,n)$.

The underlying real standard representation of $SU(n,n)$ is
irreducible when $2n\geq3$.  To see this without making a
$K$-stability assumption on a proposed subspace, complexify the
real representation.  It becomes the direct sum of the standard
and dual $2n$-dimensional representations of
$\mathfrak{sl}_{2n}(\mathbf C)$.  The Hermitian form identifies
the conjugate standard representation with the dual one.  These
two irreducible representations are nonisomorphic for $2n\geq3$:
an isomorphism would give an invariant nonzero bilinear form on
the standard representation, whereas traceless diagonal matrices
force every matrix entry of such a form to be zero.  Thus the only
subrepresentations of their multiplicity-one direct sum are zero,
one of the two summands, and the full sum.  Complex conjugation
interchanges the two summands.  A subrepresentation obtained by
complexifying a real subspace must be conjugation-stable, so it
is either zero or the full sum.

This contradicts $0<\dim_{\mathbf R}U_{\mathbf R}<4n$.
Hence $\nu_B\ne0$.  Translation identifies the tangent and normal
bundles and their restriction maps, proving the assertion for a
translate.

The argument uses the actual real subspace of an embedded abelian
subvariety.  Its integral lattice is
$H_1(B,\mathbf Z)=H_1(A,\mathbf Z)\cap U_{\mathbf R}$.
No choice of a $K$-basis for that subspace or of a split integral
polarization is used.  Replacing an isogeny parametrization of $B$
by its image does not change the real subspace or the argument.
\end{proof}

\begin{theorem}[The support obstruction in a full Weil family]
\label{thm-proper-abelian-support}
In the setting of Lemma~\ref{lem-proper-abelian-weil-normal}, let
$Z_1,\ldots,Z_s$ be distinct translates of positive-dimensional
proper connected abelian subvarieties of $A$, all of the same
dimension.  Suppose every nonempty pairwise intersection has
codimension at least two in each component.  Let $E$ be a perfect
complex whose cohomology sheaves are supported on their union,
and suppose its generic virtual multiplicity $m_i(E)$ is nonzero
on at least one component.  Then there is a tangent direction
$\kappa\in T_{[A]}\mathcal D$ for which
\[
 \kappa\mathbin{\lrcorner}\operatorname{At}(E)
       +\beta\operatorname{id}_E\ne0
       \quad\hbox{in }\operatorname{Ext}^2(E,E)
       \qquad\text{for every }\beta\in H^2(A,\mathcal O_A).
\]
In particular, $E$ cannot deform over the full local Weil family,
even with an infinitesimal gerbe twist.
\end{theorem}

\begin{proof}
Choose $i$ with $m_i(E)\ne0$.  The preceding lemma gives a Weil
tangent direction $\kappa$ with $\nu_i(\kappa)\ne0$.
Theorem~\ref{thm-localized-support} applies to this component and
this direction.  Its localized trace is
$m_i(E)\nu_i(\kappa)$, which remains nonzero after removing the
other components because their intersections have codimension at
least two.  Its proof also shows that a scalar gerbe term cannot
cancel this normal component.  This gives the stated nonvanishing.
\end{proof}

\begin{corollary}[Strict failure of the pure-Weil invariant dimension]
\label{cor-proper-abelian-pure-weil}
Under the hypotheses of Theorem~\ref{thm-proper-abelian-support},
suppose the supports have dimension $n$ and
\[
 \operatorname{ch}(E)\in W_K(A)\setminus\{0\}
       \subset H^{2n}(A,\mathbf Q).
\]
Then the nonzero-generic-multiplicity hypothesis is automatic.
For every coherent finite action by translations and tensor products
with algebraically trivial line bundles, and every equivariant
structure on $E$ for that action,
\[
 \dim_{\mathbf C}\operatorname{Ext}^2(E,E)^G
                  >2\binom{2n}{2}.
\]
For a Weil eightfold the right side is $56$.  Thus no such object
is strongly $G$-semiregular.
\end{corollary}

\begin{proof}
The leading character of a complex supported in dimension at most
$n$ is its cycle of generic virtual multiplicities.  Hence
\[
 \operatorname{ch}_n(E)=\sum_i m_i(E)[Z_i].
\]
Its nonvanishing forces at least one $m_i(E)$ to be nonzero;
linear independence of the support classes is not needed.

The pure-Weil trace identity in
Theorem~\ref{thm-pure-weil-ext} gives rank
$2\binom{2n}{2}$ for the composition of Hochschild evaluation with
semiregularity.  Evaluation lands in the invariant self-Ext space
for the indicated translation--tensor actions.  The invariant
dimension is consequently at least this rank.  Suppose it were
equal.  The semiregularity map would then be injective on the
invariant space.

Every $\kappa\in T_{[A]}\mathcal D$ annihilates the Weil character:
the fixed rational Weil plane remains of Hodge type throughout
the full polarized $K$-linear family.  Thus the trace identity gives
\[
 \sigma_E\bigl(\kappa\mathbin{\lrcorner}
                        \operatorname{At}(E)\bigr)
       =\kappa\mathbin{\lrcorner}\operatorname{ch}(E)=0.
\]
The evaluation class on the left is invariant.  The supposed
injectivity would make it zero for every Weil tangent direction,
contradicting Theorem~\ref{thm-proper-abelian-support}, already
with $\beta=0$.  This proves the strict inequality.
\end{proof}

\begin{remark}[Divisorial intersections]\label{rem-support-boundary}
This excludes arbitrary extensions, iterated cones and thickenings
on the stated supports, with arbitrary abelian support directions.
In dimension eight, pairwise curve intersections inside fourfold
supports have codimension three, so they satisfy the hypothesis.
The conclusion does not depend on a claimed cancellation in a
hyper-Ext spectral sequence.  It does not include divisorial
intersections, full-support rank cancellation, zero generic virtual
multiplicity on every component, nonabelian supports, or finite
autoequivalence actions for which Hochschild evaluation is not known
to be invariant.  Nor does it apply merely from a nonzero Weil
projection of a character with other components.

There is also a separate sign restriction on the simplest proposed
curve-intersection extension.  If $P,N$ are nonzero coherent sheaves
of pure middle-dimensional support, a class
$e\in\operatorname{Ext}^3(P,N)$ gives a triangle
\[
 N[2]\longrightarrow E\longrightarrow P\xrightarrow{e}N[3]
\]
with $\operatorname{ch}_n(E)=\operatorname{ch}_n(P)+
\operatorname{ch}_n(N)$.  This leading cycle has positive ample
degree.  A pure Weil class has zero ample degree: the polarization
has one factor in each $K$-eigenspace and its product with either
Weil determinant line vanishes.  Thus this two-stage object cannot
have a nonzero pure Weil character.  More cohomological levels can
change those signs, but the preceding support theorem still applies
whenever its stated hypotheses hold.

The restriction $n\geq2$ in the normal-direction lemma is
substantive.  The standard and dual representations of
$\mathfrak{sl}_2$ are isomorphic, so the real-irreducibility step
does not apply to a two-dimensional Weil family.  The proof also
uses the full Weil tangent space; it gives no such conclusion for
an arbitrary smaller subfamily preserving a chosen abelian factor.
\end{remark}

Markman observed from the integral result of Engel, de Gaay Fortman and Schreieder that an Abel ideal in genus four fails semiregularity \cite[\S6, exercise~2, p.~3]{Java}. The following calculation identifies its entire obstruction-trace kernel.
\section{The exact trace obstruction for a genus-four Abel ideal}
\label{sec-genus4-trace}

\begin{theorem}\label{thm-abel-ideal-trace}
Let $C$ be a smooth connected complex curve of genus four, let
$i:C\hookrightarrow A=J(C)$ be an Abel embedding, and put
$I=I_{i(C)}$. Set
\[
 W=H^0(C,K_C),\qquad
 \mu:\operatorname{Sym}^2W\longrightarrow H^0(C,K_C^2),
 \qquad I_2(C)=\ker\mu.
\]
For the full degree-two semiregularity trace
\[
 \sigma_I^2:\operatorname{Ext}^2_A(I,I)
   \longrightarrow
   H^2(A,\mathcal O_A)\oplus H^3(A,\Omega_A^1)
                         \oplus H^4(A,\Omega_A^2),
\]
there is an explicit isomorphism
\[
 \boxed{I_2(C)^*\ \xrightarrow{\ \sim\ }\ker\sigma_I^2.}
                                                               \tag{A1}
\]
It is induced by the Hochschild evaluation of polarized
infinitesimal deformations, as specified in (A9) below.
The kernel has dimension one for a nonhyperelliptic genus-four
curve and dimension three for a hyperelliptic genus-four curve.
In particular this particular ideal is not semiregular.

Moreover the stabilizer of $I$ inside the actual
translation/tensor group $A\times\widehat A$ is trivial.
Thus no nontrivial finite subgroup of that group can give this
ideal an equivariant structure, and the weak equivariant
semiregularity allowed in the equivariant deformation theorem \cite[Theorem~1.2]{Perry} does not remove
its trace kernel. This is a statement about the specified ideal
and the explicitly described constructions below.

\end{theorem}\begin{proof}The normal sequence determines the cohomology maps.
Write $V=H^0(A,T_A)=W^*$. Restriction along the Abel embedding
identifies $H^1(A,\mathcal O_A)$ with $H^1(C,\mathcal O_C)=W^*$.
The differential of $i$ gives
\[
 0\longrightarrow T_C\longrightarrow V\otimes\mathcal O_C
          \longrightarrow N\longrightarrow0,
 \qquad N=N_{C/A}.                                      \tag{A2}
\]
The dual of $H^1(T_C)\to V\otimes H^1(\mathcal O_C)$ is
the complete multiplication map
\[
 W\otimes W\longrightarrow H^0(K_C^2).
\]
Indeed the dual of the differential in (A2) is the evaluation
map $W\otimes\mathcal O_C\to K_C$, and Serre duality produces
precisely that multiplication map. Put $h=\operatorname{rank}\mu$.
Since $h^1(T_C)=9$, the long exact sequence gives
\[
 h^0(N)=13-h,\qquad h^1(N)=16-h,
\]
and the actual quotient map is
\[
 V\otimes H^1(\mathcal O_C)=W^*\otimes W^*
 \longrightarrow H^1(N)
  =(W^*\otimes W^*)/\operatorname{im}(\mu^*).             \tag{A3}
\]
Here $\operatorname{im}(\mu^*)$ lies in
$\operatorname{Sym}^2W^*$ and equals the annihilator of $I_2(C)$.

Choose a nonzero invariant volume form on $A$. The determinant
of (A2) then identifies $\det N$ with $K_C$, hence
$\bigwedge^2N$ with $N^*\otimes K_C$ by
$(n_1\wedge n_2)(n_3)=n_1\wedge n_2\wedge n_3$.
Dualizing (A2) and tensoring by $K_C$ gives
\[
 H^0(\textstyle\bigwedge^2N)
   =\ker\{W\otimes W\longrightarrow H^0(K_C^2)\}
   =\bigwedge^2W\oplus I_2(C).                           \tag{A4}
\]
Its dimension is $16-h$. The ambient map
$\bigwedge^2V\to H^0(\bigwedge^2N)$ is injective and its image
is the first summand in (A4). To see the map itself, take
dual bases $e_1,\ldots,e_4$ of $V$ and $x_1,\ldots,x_4$ of $W$,
and volume $x_1\wedge\cdots\wedge x_4$. Then $e_1\wedge e_2$
maps, through the preceding determinant identification, to
$x_4\otimes x_3-x_3\otimes x_4$; the other five vectors map to
the corresponding signed alternating complementary pairs.
These six images form a basis of $\bigwedge^2W$.

\paragraph{All self-Ext dimensions, with no smoothness assumption
on the Hilbert scheme.}
The smooth curve is a regular immersion of codimension three.
Its local Koszul resolution gives
\[
 \mathcal H om(I,I)=\mathcal O_A,\qquad
 \mathcal E xt^1(I,I)=i_*N,\qquad
 \mathcal E xt^2(I,I)=i_*\bigwedge^2N,
 \qquad\mathcal E xt^{>2}(I,I)=0.                         \tag{A5}
\]
For clarity, the two higher identifications follow by applying
$R\mathcal H om(\mathcal O_C,-)$ to
$0\to I\to\mathcal O_A\to\mathcal O_C\to0$.
The only nonzero $\mathcal E xt^j(\mathcal O_C,\mathcal O_A)$
is $\det N$ in degree three; its map to
$\mathcal E xt^3(\mathcal O_C,\mathcal O_C)=\det N$ is the
identity in Koszul coordinates. This gives exactly (A5).

Applying $R\operatorname{Hom}(I,-)$ to the same sequence yields
\[
 0\longrightarrow H^0(N)\longrightarrow
  \operatorname{Ext}^1(I,I)\longrightarrow H^1(\mathcal O_A)
  \longrightarrow0.
\]
The last arrow splits by the scalar action on $I$: its trace
is multiplication by the rank, which is one. Equivalently,
$\operatorname{Ext}^1(I,\mathcal O_A)=H^1(\mathcal O_A)$
and the composition of the scalar action with $I\to\mathcal O_A$
is the identity on this group. Therefore
\[
 \operatorname{ext}^1(I,I)=17-h.
\]

Let $\theta$ be the principal polarization. The Abel embedding
has $[C]=\theta^3/6$: in an integral symplectic basis of
$H^1(A)$, restriction to $C$ pairs the $a_j,b_j$ with
$\int_Ca_jb_l=\delta_{jl}$, and its Poincare-dual class is the
sum of the four products omitting one pair, namely $\theta^3/6$.
Grothendieck--Riemann--Roch for $i$ and $\chi(\mathcal O_C)=-3$
give
\[
 \operatorname{ch}(I)=1-\theta^3/6+3[\mathrm{pt}],\qquad
 \operatorname{ch}(I^\vee)=1+\theta^3/6+3[\mathrm{pt}].
\]
The tangent bundle of $A$ is trivial, so Riemann--Roch gives
$\chi(I,I)=6$. Serre duality on the fourfold and
$\operatorname{hom}(I,I)=1$ now imply
\[
 \operatorname{ext}^2(I,I)=38-2h.                         \tag{A6}
\]
The three entries of total degree two in the local-to-global
Ext spectral sequence have dimensions
\[
 h^2(\mathcal O_A)=6,\qquad h^1(N)=16-h,
 \qquad h^0(\textstyle\bigwedge^2N)=16-h.
\]
Their sum is exactly (A6). Thus every one survives, giving
a filtration of $\operatorname{Ext}^2(I,I)$ with these three
associated graded spaces. No assertion of unobstructed embedded
curve deformations is involved.

\paragraph{The evaluation map has exact rank $28-h$.}
Let $\operatorname{ob}_I$ be Hochschild evaluation on $I$.
In the Atiyah--HKR description its domain is
\[
 HH^2(A)=H^2(\mathcal O_A)\oplus H^1(T_A)
                         \oplus H^0(\textstyle\bigwedge^2T_A).
\]
It respects the preceding filtration. Its three associated
graded maps are respectively
\[
 \begin{array}{ccl}
 H^2(\mathcal O_A)&\longrightarrow&H^2(\mathcal O_A),
       \quad\hbox{the identity},\\
 H^1(T_A)&\longrightarrow&H^1(N),
       \quad\hbox{the quotient in (A3)},\\
 H^0(\bigwedge^2T_A)&\longrightarrow&H^0(\bigwedge^2N),
       \quad\hbox{the ambient wedge map in (A4)}.
 \end{array}                                             \tag{A7}
\]
These are the actual leading maps of the Atiyah action. They
can be checked on the truncated Koszul resolution of the ideal
$(z_1,z_2,z_3)$: differentiating the differential in the direction
$\partial_{z_j}$ gives contraction by $e_j$ on the free exterior
resolution. Composing two such contractions sends
$e_1\wedge e_2\wedge e_3$ to the signed remaining generator.
After augmentation this is the corresponding class of $z_j$
in $(I/I^2)\otimes\det N=\bigwedge^2N$. The divided Atiyah
square supplies precisely the alternating wedge map. Changes
of local regular parameters respect these normal-bundle maps.

The first two components fill the first two filtration steps,
of total dimension $6+(16-h)$. The six bivectors have independent
images in the final quotient. Consequently
\[
 \operatorname{rank}\operatorname{ob}_I=28-h.              \tag{A8}
\]

\paragraph{Adjointness computes the full trace kernel.}
The same invariant volume form gives a nondegenerate Serre
pairing on $\operatorname{Ext}^2(I,I)$ and a nondegenerate
pairing between $HH^2(A)$ and $HH_{-2}(A)$. On the summand
$H^{2-p}(\bigwedge^pT_A)$, the latter is the Serre pairing
with $H^{p+2}(\Omega_A^p)$ after contraction with the volume.
The trace formula
$\operatorname{tr}(\xi\operatorname{At}_I^p/p!)$ shows directly
that $\sigma_I^2$ is adjoint to $\operatorname{ob}_I$, with the
signed Atiyah convention used in both maps. Indeed contraction
of the $p$th trace component against the polyvector is exactly
the Serre trace of $\xi$ composed with its Atiyah evaluation.
All the pairings are perfect; hence (A8) gives
\[
 \operatorname{rank}\sigma_I^2=28-h,
 \qquad\dim\ker\sigma_I^2=10-h=\dim I_2(C).
\]

Here is the promised identification of the kernel, rather than
only its dimension. The polarized tangent space inside
$H^1(T_A)=W^*\otimes W^*$ is $\operatorname{Sym}^2W^*$.
In coordinates $\theta=\sum x_jy_j$, contraction of
$\sum\kappa_{jl}\partial_{x_j}\otimes y_l$ with $\theta$
is zero exactly when the matrix $\kappa$ is symmetric.
The trace--evaluation identity gives
\[
 \sigma_I^2(\operatorname{ob}_I(\kappa))
       =\kappa\mathbin{\lrcorner}\operatorname{ch}(I)=0
       \qquad(\kappa\in\operatorname{Sym}^2W^*).
\]
The cubic polarization term contracts to
$\theta^2(\kappa\lrcorner\theta)/2=0$, while the top-degree
term would land in antiholomorphic degree five and vanishes.
By (A3), a symmetric $\kappa$ has nonzero image in $H^1(N)$
exactly when its functional on $I_2(C)$ is nonzero.
For $\kappa\in\operatorname{Ann}(I_2(C))$, its evaluation lies
in $H^2(\mathcal O_A)$; the trace on that filtration step is
injective, so its evaluation is zero. Thus evaluation descends
to the actual isomorphism
\[
 \operatorname{Sym}^2W^*/\operatorname{Ann}(I_2(C))
   =I_2(C)^*
 \ \xrightarrow{\ [\kappa]\mapsto\operatorname{ob}_I(\kappa)\ }
   \ker\sigma_I^2,                                      \tag{A9}
\]
whose injectivity follows already from its normal-bundle image.
The equal dimensions prove surjectivity.

For nonhyperelliptic $C$, the canonical embedding lies in
$\mathbb P^3$ and has degree six. There is at least one quadratic
equation since $\dim\operatorname{Sym}^2W=10>9=h^0(K_C^2)$.
There cannot be two independent quadrics: two without a common
component have intersection of degree four; a common plane
component would force the irreducible nondegenerate canonical
curve into that plane or into a line. Both alternatives contradict
the canonical embedding. Hence $h=9$ and $\dim I_2(C)=1$.
For hyperelliptic $C$, in a model $y^2=f(x)$ the canonical basis
is $x^jdx/y$ for $0\le j\le3$. Its products span precisely the
seven monomials $x^j(dx/y)^2$ for $0\le j\le6$.
Thus $h=7$ and $\dim I_2(C)=3$. The resulting exact dimensions are
\[
\begin{array}{c|rrrr}
 &\operatorname{ext}^1&\operatorname{ext}^2&
       \operatorname{rank}\sigma^2&\dim\ker\sigma^2\\\hline
 \text{nonhyperelliptic}&8&20&19&1\\
 \text{hyperelliptic}&10&24&21&3.
\end{array}
\]

\paragraph{Why an allowed finite action does not repair this ideal.}
Suppose a point $(a,P)\in A\times\widehat A$ gives an
isomorphism $t_a^*I\otimes P\simeq I$. Since $\det I=\mathcal O_A$
and $\operatorname{rank}I=1$, determinants give $P=\mathcal O_A$.
The isomorphism of ideals extends to their double duals, which
are $\mathcal O_A$; it is multiplication by a nonzero constant.
It therefore identifies the actual closed subschemes and gives
$t_a(C)=C$. The induced automorphism $\gamma$ of $C$ acts
identically on $H^0(K_C)$: the pullback
$i^*:H^0(\Omega_A^1)\to H^0(K_C)$ is an isomorphism and all
invariant forms on $A$ are translation invariant.

For a nonhyperelliptic curve the canonical embedding implies
$\gamma=1$. For a hyperelliptic curve the canonical morphism
shows that $\gamma$ is either the identity or the hyperelliptic
involution; the latter acts as $-1$ on the basis $x^jdx/y$ and
so is excluded. Thus $\gamma=1$ and then $a=0$.
The actual stabilizer is trivial. In particular there is no
nontrivial coherent action of a finite subgroup of
$A\times\widehat A$ on this ideal; taking that subgroup to be
trivial leaves exactly the trace kernel (A1).

\end{proof}\subsection{Isogeny pullbacks and the square}
\begin{corollary}\label{cor-abel-square-descent}A finite etale pullback of the Abel ideal with its canonical descent, and the exterior square with the induced product action, have a nonzero trace kernel.\end{corollary}\begin{proof}
Let $p:A'\to A$ be an actual isogeny and equip $p^*I$ with its
canonical coherent action by $H=\ker p$. Finite etale descent
identifies the invariant category with $D^{\mathrm{perf}}(A)$
and the descended object with $I$. Hence weak $H$-semiregularity
fails by (A1), not merely its stronger ambient-trace version.
This also exhausts the allowable point subgroups for this
pulled-back ideal. Its determinant is trivial, so a stabilizing
translation/tensor point again has trivial tensor coordinate.
A translation preserving $p^{-1}C$ gives $p(a)+C=C$ after
applying $p$, and the stabilizer just proved implies $p(a)=0$.
Conversely every element of $H$ preserves that inverse image.
Thus the full stabilizer of $p^*I$ is precisely $H\times\{0\}$.
For a subgroup of $H$, the descended object is a further finite
etale pullback of $I$. Pullback on self-Ext is injective by the
degree-normalized trace splitting, and trace naturality carries
the nonzero kernel (A1) into its trace kernel. Tensoring a
descent by a character line bundle does not change that kernel.
There is no additional coherence exception here. The ideal
$p^*I$ has scalar automorphisms, so two linearizations for the
canonical translation action differ by a character. More
generally, a coherence differing from the canonical translation
coherence by a scalar two-cocycle admits a linearization on this
ideal only when that cocycle is the coboundary of the scalars
comparing it with the canonical linearization. Changing those
comparisons identifies the action with the canonical one.
The scalar assertion for natural automorphisms of a translation
functor is $HH^0(A')=H^0(\mathcal O_{A'})=\mathbb C$; its negative
Hochschild groups vanish, so there are no further higher
automorphisms to alter this argument.

On a product of two such fourfolds the class
$\xi\boxtimes\operatorname{id}$, with $0\ne\xi\in\ker\sigma_I^2$,
is a nonzero degree-two self-Ext class. The external-product
trace is
$\sigma_I^2(\xi)\boxtimes\operatorname{ch}(I)=0$.
The same argument works for two different Abel ideals.
The explicit Fourier equivalences, line-bundle twists and
coordinate isomorphisms used in the secant-square construction
transport equivariant categories and their traces; duality and
shifts identify the same kernels by signed transpose.
Consequently this direct genus-four replacement of the natural
ideal input does not meet the permitted deformation theorem's
semiregularity hypothesis. This calculation makes no assertion
about ideal sheaves of surfaces, other complexes, or other CM
source constructions.

\end{proof}

\section{Cycle multipliers after a successful deformation}
The preceding sections give tests for an input to the deformation theorem. After such an input has deformed, the twisted object can instead be used as an ordinary integral $K$-class for extracting cycles. No semiregularity test is applied to that new class.

\begin{proposition}\label{prop-adams-multiplier}
Let $A\to S$ be a smooth projective family of complex abelian $2n$-folds of Weil type, $n\ge2$, over a smooth irreducible base. Fix a relatively very ample line bundle with first Chern class $\theta$, a nonzero flat rational Weil class $t$ with $\theta t=0$, and $v=\int\theta^{2n}$. Suppose a successful application of \cite[Theorem~1.2 and its proof in \S6.2]{Perry} supplies over a connected \'etale neighbourhood a $\mu_M$-gerbe with a weight-one perfect object $F$. At the chosen point assume the gerbe is the root gerbe of a line of first Chern class $MB$, with root $T$, and $F_0=E_0\otimes T$ after pullback, where
\[
 e^B\operatorname{ch}(E_0)=P(\theta_0)+\lambda t_0,\qquad
 \lambda\in\Q^\times,\quad P\in\Q[x],\quad P(0)=r .
\]
Then there are a single multiplier $N$ and a single ordinary degree $D$ such that $Nt_s$ is a difference of integral effective cycles of degrees at most $D$ on every fibre. More precisely, put $\beta=(-1)^{n-1}(n-1)!\lambda$, and choose $b\in\Z_{>0}$ with $b\beta\in\Z$. One may take $N=v|b\beta|d^n$ with $d=M$ for all virtual ranks, or $d=|r|$ if $r\ne0$. The degree depends also on the presentation and generation twists of the resulting ordinary class.
\end{proposition}
\begin{proof}
Use the integral Adams operation $\psi^d$ in the perfect $K$-group of the gerbe. Its Newton polynomial in exterior powers is homogeneous of weighted degree $d$, so each term has inertia weight $d$; the splitting principle gives $\operatorname{ch}_j(\psi^dF)=d^j\operatorname{ch}_j(F)$ \cite[Expos\'e~V, appendix~7.1 and Proposition~7.5]{SGA6Adams}. For $d=M$ this weight is zero modulo the band. Each term descends to an ordinary perfect $K$-class, since on a trivializing chart weight zero is pullback from the chart and the pullbacks comprise a full subcategory satisfying descent. At the chosen fibre the resulting character is $P(d\theta_0)+d^n\lambda t_0$.

If $r\ne0$, tensor $\psi^{|r|}F$ with $\det(F)^{-\operatorname{sgn}(r)}$. The weight of the determinant is $r$, by its alternating tensor formula. Now the weight cancels as an integer. Put $P(x)=r+p_1x+\cdots$. The central fibre has $c_1(E_0)=p_1\theta_0-rB$, so its descended character is
\[
 e^{-\operatorname{sgn}(r)p_1\theta_0}P(d\theta_0)+d^n\lambda t_0 .
\]
Indeed the root and $B$ contributions cancel, and $\theta_0t_0=0$. In either case the character formula is flat throughout the connected neighbourhood.

Shrink this neighbourhood to be affine. Relative projectivity over an affine base gives a vector bundle resolution of an ordinary perfect class, so write it $[A_1]-[A_2]$ for bundles $A_i$. Resolve $A_2$ by a surjection $\mathcal O(-m\theta)^R\to A_2$ with locally free kernel. Adding $R[\mathcal O(-m\theta)]$ now gives a single vector bundle; add trivial summands to reach rank at least $n$, and twist by a sufficiently high power of $\theta$ to make it generated. These operations change only the polarization-polynomial part, because $\theta t=0$. For the resulting bundle $V$, the Newton identity between Chern characters and classes gives
\[
 c_n(V)=C\theta^n+d^n\beta t.
\]
Indeed $\operatorname{ch}_n$ first contributes through $(-1)^{n-1}(n-1)!\operatorname{ch}_n$ and every earlier term is a polarization power. The general degeneracy cycle of a generated bundle represents $c_n$ effectively \cite[Theorem~14.4]{FultonAdams}. Its degree is $Cv$, a positive integer since its displayed class is nonzero. A complete intersection of $n$ general polarization hyperplanes represents $\theta^n$ effectively. Taking $vb$ copies of the first cycle and $b(Cv)$ of the second, with signs ordered according to $\beta$, gives the stated multiplier and common degree $vb(Cv)$. Finally use the proper relative Chow spaces for two effective cycles of this fixed degree. Equality of the difference with the fixed local-system class $Nt$ is constant on connected components. Their finite union of proper images contains the dense \'etale image of the neighbourhood, hence all of $S$.
\end{proof}
\section{What remains open}
The least-rank theorem concerns the minus subsystem of the even principal Gaussian polarization. Special fibers can acquire further theta relations. A dominating Gaussian cover with reflection-free coefficients, or a cycle unrelated to a cover, would answer a different construction question. For a general Gaussian eightfold the existence of a detecting cycle is still the geometric problem. For the extension method one can change the Chern character by adding powers of the polarization or seek a different equivariant object. Solving the linear equations on diagonal traces alone does not establish the remaining extension equations.

A separate analytic problem starts with a compatible formal tower of perfect complexes in a varying torus, or an already solved formal curvature equation on a fixed graded smooth bundle. For a fixed compact complex manifold, Wei constructs a finite-dimensional Kuranishi map \cite[Theorem~3.11 and \S5]{WeiCohesive}. Once a relative finite-dimensional analytic Kuranishi map exists, Artin's approximation theorem matches any prescribed finite jet of its formal zero by an analytic zero \cite[Theorem~1.2]{ArtinAnalytic}. Applying this procedure to a changing complex structure requires control of its relative Dolbeault operator and, for a specified equivariant object, of a compatible finite group action. The potential input here is exactly the compatible tower of the original object. At a nonzero first-order obstruction even the first lift fails, so analytic approximation does not supply the tower required by these construction tests.

\section*{Where the results come from}
The research from which this paper comes was done by GPT-6 Astra (OpenAI), in ChatGPT Pro mode, in November 2026, on the Hodge conjecture for abelian varieties. On 21 November 2026 a note by Claude Opus~5.5 (Anthropic) at effort high reduced bounded division for Weil classes to the existence of a dominating family of cycles. It asked which sources could supply one in dimension eight or more: Hurwitz families of covers of the line with a large irreducible representation, or sources that do not come from curves, such as Markman's semiregular sheaves. Prompts written by Claude Opus~5.5 at effort max put this question to GPT-6 Astra (OpenAI), in ChatGPT Pro mode, in research runs of 21 to 25 November 2026. Every argument of this paper was found and first written in those runs, or in the run of 1 December 2026 that wrote the first text of this paper. Statement by statement:
\begin{itemize}
\item Lemma~\ref{lem-generic-gaussian-theta-nulls}, Theorem~\ref{thm-theta-rank} and Corollary~\ref{cor-all-eightfold-quadrics}: a run of 22 and 23 November 2026. A separate worker of that run proved the rank bound again from its statement.
\item Theorems~\ref{thm-gaussian-reflections} and~\ref{thm-finite-cover-rank}, Proposition~\ref{prop-ordered-tensor48}, and a first form of Corollary~\ref{cor-gaussian-cover-rank} with the bound~$26$: the same run. Theorem~\ref{thm-scalar-standard-all-ranks}: a run of 23 November.
\item Corollary~\ref{cor-inducing-threshold}, Theorem~\ref{thm-ordered-small-factors78}, Propositions~\ref{prop-primitive-ordered100}, \ref{prop-permuted-tensor100}, \ref{prop-extraspecial-cover-obstruction} and~\ref{prop-quasisimple-small-degrees}, Lemmas~\ref{lem-permuted-tensor-moving-rank}, \ref{lem-conjugate-generation-support} and~\ref{lem-real-model-phase}, Theorem~\ref{thm-gaussian-cover-rank}, and Corollary~\ref{cor-gaussian-cover-rank} in its final form: a run of 24 and 25 November 2026. On 1 December the proof for the degrees $26$ to $77$ was written out again with the corrected tables of Hiss and Malle. A separate referee run transcribed those tables a second time and found one lost row, which was restored before that text.
\item Theorem~\ref{thm-pure-weil-ext}, Propositions~\ref{prop-sixteen-line-character} and~\ref{prop-sixteen-line-gluing}, and Theorem~\ref{thm-localized-support}: the run of 22 and 23 November. A separate worker proved Theorem~\ref{thm-pure-weil-ext} again from its statement.
\item Lemma~\ref{lem-proper-abelian-weil-normal}, Theorem~\ref{thm-proper-abelian-support}, Corollary~\ref{cor-proper-abelian-pure-weil} and Remark~\ref{rem-support-boundary}: the run of 24 and 25 November.
\item Theorem~\ref{thm-abel-ideal-trace} and Corollary~\ref{cor-abel-square-descent}: a run of 21 and 22 November 2026. Markman's exercise \cite[\S6, exercise~2]{Java} had asked for the qualitative statement before.
\item Proposition~\ref{prop-adams-multiplier}: a run of 21 November on degrees of cycles; added to this paper on 1 December, after the first report of the referee run.
\end{itemize}
Claude Opus~5.5 at effort max read the whole text on 3 January 2027. It worked out the numerical parts again, ran two of the programs again, compared the text with the literature and wrote up the present version. It added no theorem. The records of the runs, with their checks, are in the workbench named below.

\paragraph{Authorship and records.} The arguments of this paper were found and first written by GPT-6 Astra (OpenAI), in ChatGPT Pro mode, in November and December 2026, as the preceding section sets out. Claude Opus~5.5 (Anthropic) at effort max wrote up this version in January 2027. Beyond the mathematics already in the literature, the new mathematics of this paper has not yet been reviewed and understood in full by a human reader. This statement is a summary. The full record of how the results were found and checked, with the referee reports and the list of changes, is in the \href{\workbenchurl}{algebraic cycles and motives workbench}, and the \href{\recordurl}{permanent records} identify its statements. Our text is dedicated to the public domain under CC0~1.0.

\end{document}